\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\usepackage{xcolor}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Stability in the normalized Lech inequality}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Stability in the Sharp Lech Inequality and Exact Recursions for Maximal Multiplicity},
  pdfkeywords={Hilbert-Samuel multiplicity, Lech inequality, integral closure, punctual Hilbert schemes, polynomial systems}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\ord}{ord}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Stability in the Sharp Lech Inequality and Exact Recursions for Maximal Multiplicity}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
In a regular local ring of dimension $n\ge2$, the excess colength
in the sharp Lech inequality bounds the order defect and controls
the Hilbert function above the order of an ideal. For integrally
closed ideals in a complex power series ring it also bounds the
dimension of a family of distinct ideals, without an additive term.
The best dimension constant in the plane is $2+\sqrt2$.
Write $\mathcal E_n(B)$ for the largest multiplicity at colength at
most $B$ and $A_d=\binom{d+n-1}{n}$. For all sufficiently large
$d$ we prove that
$\mathcal E_n(A_d+T)=d^n+\mathcal E_n(T)$ throughout
$0\le T<A_{d+1}-A_d$ in dimensions two and three, and for
$T^{(n-1)^2/n^2}\le\epsilon_n d$ within this interval in higher
dimensions. In every dimension we determine the oscillating third
term throughout the interval. For polynomial systems with
sufficiently many equations, the recursion takes the form of a
maximum over lists of local costs on the exceptional divisor.
\end{abstract}



\section{Introduction}

Let $(R,\mathfrak m)$ be a regular local ring of dimension $n\ge2$.
For an $\mathfrak m$-primary ideal $I$ write $L=\ell(R/I)$,
$e=e(I)=\lim_{k\to\infty} n!\ell(R/I^k)/k^n$, $z=e^{1/n}$ and
$a=\operatorname{ord} I=\max\{d:I\subseteq\mathfrak m^d\}$.
Set
\[
 P_n(y)=\prod_{i=0}^{n-1}(y+i),\quad A_d=P_n(d)/n!,\quad
 H=L-\frac{P_n(z)}{n!},\quad t=L-A_a.
\]
The sharp normalized Lech inequality \cite[Theorem~1.1]{LiLech}
says that $H\ge0$, with equality precisely for powers of
$\mathfrak m$. We take that inequality and the two coordinate
estimates in \cite[Theorems~3.1 and~4.1]{LiLech} as inputs.
How much room is there for an ideal to move when $H$ is small?
How much multiplicity can one gain with $T$ more
units of colength than a power requires?

\paragraph{Single ideals and families.}
The order estimate in Theorem~\ref{thm:order} gives
\[
 n!H\ge \frac{n}{2(n-1)}z^{n-1}(z/a-1).
\]
For $\alpha=(n-1)/n$, Theorems~\ref{thm:res}
and~\ref{thm:profile} give $t^\alpha\ll_n H$ and determine
the limiting Hilbert function above order $a$ when the sharp
small-scale bound is approached. For an irreducible family
$\mathcal T$ of integrally closed ideals supported at the origin in
$\mathbb C[[x_1,\ldots,x_n]]$ we obtain
\[
                    \dim\mathcal T\le C(n) H
\]
at its geometric generic ideal (Theorem~\ref{thm:dim}).
The dimension counts distinct ideals inside a punctual Hilbert
scheme. The power $\mathfrak m^a$ leaves no error term even as
$a$ grows. Replacing $H$ by $L-e/n!$ would leave an allowance
of order $a^{n-1}$ on this single ideal. We give an explicit admissible
constant in every dimension. In the plane the optimal constant is
$2+\sqrt2$ and a family of length-two ideals attains it.

\paragraph{Two extremal problems.}
For nonnegative integral $B$ let $\mathcal E_n(B)$ be the largest
multiplicity at colength at most $B$, with $\mathcal E_n(0)=0$.
For $m=n+p$ complex polynomials with zero constant terms let
$M_p(n,q)$ denote the largest generic multiplicity in a family
of codimension at most $q$ in sufficiently high degrees.
For $p=0$ this is the local extremal problem
of \cite[Section~1.1]{Puk}, in the range where the degree
bound is sufficiently high. For $p>0$ we use Hilbert--Samuel
multiplicity, which need not equal the colength. Proposition~\ref{prop:envelope}
gives a description by ideal families. For $p=0$ its independence
of a common degree bound $N\ge q+1$ is the equal-degree case
of \cite[Conjecture~1.1(i)]{Puk}. The large-row asymptotics in
Section~\ref{sec:third} concern a different range of $m$.

Write $B=A_d+T<A_{d+1}$, $T\ge0$. One consequence of
Theorem~\ref{thm:third} is that as $T\to\infty$ in these intervals,
\[
  \mathcal E_n(B)=d^n+n!T-\binom n2(n!T)^\alpha+o(T^\alpha).
\]
The ratio in \eqref{eq:osc} shows how the position inside an interval
determines the first term beyond the smooth two-term approximation.
For all sufficiently large $d$ the recursion
\[
               \mathcal E_n(A_d+T)=d^n+\mathcal E_n(T)
\]
is exact when $T^{\alpha^2}\le\epsilon_n d$ inside the interval.
In particular this covers the \emph{entire} interval in dimension
three, since $T=O(d^2)$ and $2\alpha^2=8/9$. By contrast, the
identity fails at $n=3$, $d=T=3$
(Example~\ref{ex:small}). For $M_p$ put $B=1+q/m$ and take
$m$ above a constant depending only on $n$. Under the condition
$T^{\alpha^2}+T^\alpha/m\le\epsilon_n d$, one maximizes over lists of
local problems, each consuming $p+1$ extra conditions
(Theorem~\ref{thm:recur}). In the plane we give an exact
integer optimization for every row count and budget. For $m\ge3$
the largest affordable weight occurs in some optimum from $d=53$
onwards and in every optimum from $d=151$ onwards. Section~\ref{sec:plane} includes an integer
verification of these sharp uniform thresholds.

\paragraph{Earlier work and method.}
The asymptotic ratio between multiplicity and colength is studied by
Huneke, Ma, Quy and Smirnov \cite{HMQS} and Chen and Liu \cite{CL}.
Ma and Smirnov \cite{MS} study the optimal Lech constant of a ring
and formulate a coordinate inequality for monomial ideals.
Here the ring is regular and fixed. We measure the excess for
individual ideals and ask how integer budgets affect the maximum.
The sharp normalized bound and its equality case are due to
\cite{LiLech}. In dimension two the order refinement follows
from the classical point formulas recalled in
\cite[Theorems~4.1--4.3]{HSV}. We give a dimension-independent
argument by retaining a distinguished coordinate.

Subtracting the degree simplex from the standard monomials leaves
a lower set whose projections are controlled by the excess.
A translation makes its continuous complement convex. To obtain
an exact recursion one must ultimately use zero translation.
We show that a long horizontal tail would consume more volume
deficit than an extremizer can afford, by applying the same
interpolation estimate on successive suborthants.
For polynomial systems the cost of moving the ideal also matters.
We bound this cost by applying the multiplier ideal test to minors
of coefficient derivatives, then cancelling the contribution of
a power of the maximal ideal in a complete intersection.

\paragraph{Conventions and inputs.}
Write $l(I)=\ell(R/I)$, with the ambient ring understood.
A primary ideal here is understood to be primary for the maximal
ideal unless another prime is specified. All weights, costs and
colength budgets are integers. The effective budget $1+q/m$ for
equations and its remainder need not be integral.
The symbol $\ll_n$ allows a constant depending only on $n$.
For a monomial ideal $I$ and a nonempty set $B$ of variables
let $v_B$ be the multiplicity of its image $I_B$ in those variables.
This equals $|B|!$ times the volume of the complement of its
Newton polyhedron in the corresponding orthant.
We use $c(n,j)$ for the coefficient of $y^j$ in $P_n(y)$.
For clarity, \cite[Theorem~3.1]{LiLech} with a fixed distinguished
index $h$ bounds $v_{[n]}$ above by
\[
  \sum_{j=1}^n(-1)^{n-j}S(n,j)j!\,
   \underset{|B|=j,\ h\in B}{\operatorname{avg}} l(I_B),
\]
where $S(n,j)$ is a Stirling number of the second kind.
The geometric mean of the $v_B$ over all $j$-sets is at least
$v_{[n]}^{j/n}$ by \cite[Theorem~4.1]{LiLech}.
In a regular local ring we take initial forms in the polynomial
associated graded ring, then a monomial initial ideal there. Both
steps preserve the Hilbert function and increase multiplicity weakly,
since the initial ideal of each power contains the corresponding
power of the initial ideal. Conversely, substituting any regular
system of parameters in a fixed monomial ideal gives the same power
colengths in every regular local ring of this dimension. Indeed the
parameter monomials outside the exponent ideal of each power count
its graded length. Expanding coefficients to finite order in a
fixed set of residue representatives suffices, since carrying a
coefficient to the next order adds multiples of the same monomial.

\section{A refinement at prescribed order}
\label{sec:order}

\subsection{Keeping one coordinate out of the average}

We strengthen \cite[Theorem~1.1]{LiLech}
in a regular local ring by retaining the order
$a=\max\{i:I\subseteq\mathfrak m^i\}$. Two ideals of
the same multiplicity but different orders can then have
different lower bounds on their colengths.

\begin{theorem}[Multiplicity, order and colength]\label{thm:order}
Let $I$ be primary for the maximal ideal of a regular
local ring of dimension $n\ge2$. Put
\[
  z=e(I)^{1/n},\qquad a=\operatorname{ord} I,\qquad
  u=(e(I)/a)^{1/(n-1)} .
\]
Then $a\le z\le u$ and
\begin{equation}\label{eq:refined}
 \boxed{\quad
 n!\ell(R/I)\ge P_n(u)-
      \frac{u-a}{n-1}\left(P_n'(u)-\frac{P_n(u)}{u}\right).
 \quad}
\end{equation}
In particular the excess in the normalized Lech inequality
satisfies
\begin{equation}\label{eq:stability}
  n!\ell(R/I)-P_n(z)\ge
     \frac{n}{2(n-1)}\,z^{n-1}\left(\frac za-1\right).
\end{equation}
\end{theorem}

For $n=2$ the first bound is $2\ell(R/I)\ge e(I)+e(I)/a$.
Indeed, in the plane all infinitely near orders are at most
$a$. Thus their weighted sum is at least $e(I)/a$ and one can
apply the point formulas to $\overline I$ \cite{HSV}.
For $n=3$ it reads
\[
     6\ell(R/I)\ge e(I)+\tfrac32(u^2+au)+2u .
\]
The linear dependence on $z/a-1$ in \eqref{eq:stability}
uses the freedom to choose the distinguished variable
in \cite[Theorem~3.1]{LiLech}. An average over all variables
would discard this first-order effect.

\begin{proof}
As $I\subseteq\mathfrak m^a$, $e(I)\ge a^n$.
The right side of \eqref{eq:refined} is
\begin{equation}\label{eq:expanded}
 \sum_{j=1}^n c(n,j)
     \left(\frac{n-j}{n-1}u^j+\frac{j-1}{n-1}a u^{j-1}\right),
\end{equation}
which is increasing in $e(I)$ for fixed $a$. Passage to
ordinary initial forms and then to a monomial initial ideal
preserves $a$ and colength while increasing multiplicity
weakly, as in \cite[Theorem~1.1]{LiLech}. It suffices to
prove \eqref{eq:refined} for a monomial ideal.

Write $v=e(I)$, let $P$ be the Newton polyhedron and set
$b_i=v_{[n]\setminus\{i\}}$ in the notation of
\cite[Theorem~4.1]{LiLech}. We recall the supporting inequality
\cite[Eq.~(4.2)]{LiLech} and give a direct flux proof. For every $w\in P$,
\begin{equation}\label{eq:flux}
                            v\le\sum_i w_i b_i .
\end{equation}
Indeed apply the divergence theorem to the field $x-w$
on the bounded polyhedral complement of $P$. Its divergence
is $n$. On each facet separating this complement from $P$
the outward normal points into $P$, so the flux there
is nonpositive by convexity. The flux on $x_i=0$ equals
$w_i$ times the face volume. Multiply by $(n-1)!$ to get
\eqref{eq:flux}. Taking $w$ an exponent of order $a$
shows that some $b_i\ge v/a=u^{n-1}$. Fix such an $i$.

For any distinguished coordinate $h$, the inversion used in
\cite[Corollary~3.2]{LiLech} can be performed before averaging
over the distinguished coordinate. It gives
\begin{equation}\label{eq:pivot}
  n!\ell(R/I)\ge
     \sum_{j=1}^n c(n,j)\,
        \underset{|B|=j,\ h\in B}{\operatorname{avg}} v_B .
\end{equation}
To check this version, apply \cite[Theorem~3.1]{LiLech}
inside every $s$-element set containing $h$, always keeping
$h$ distinguished. Its surviving $j$-sets are uniform
among those containing $h$. The same triangular inversion
therefore applies, since
$\sum_{s=j}^n c(n,s)(-1)^{s-j}S(s,j)=\delta_{nj}$ and
$c(n,s)\ge0$.

Average \eqref{eq:pivot} over $h\ne i$. The contribution
of $j$-sets omitting $i$ has weight $(n-j)/(n-1)$ and that
of $j$-sets containing $i$ has weight $(j-1)/(n-1)$,
uniform within each group. For $1\le j<n$ let $G_0,G_1$
be the geometric means of $v_B$ in these two groups.
\cite[Theorem~4.1]{LiLech} applied first in the face
omitting $i$ and then in the full space gives
\[
        G_0\ge b_i^{j/(n-1)}\ge u^j,\qquad
                     G_0^{n-j}G_1^j\ge v^j .
\]
Consequently the weighted arithmetic average is at least
\[
   \frac{n-j}{n-1}G_0+
          \frac{j-1}{n-1}v\,G_0^{-(n-j)/j}.
\]
This expression is increasing for $G_0\ge v^{j/n}$, by
differentiation. Substituting $u^j$ gives exactly the
$j$th expression in parentheses in \eqref{eq:expanded}.
At $j=n$ the term is $v$. This proves the first assertion.

For each $j$ the expression in parentheses is at least
$z^j$, as is also seen by the same monotonicity at
$G_0=z^j$. For $j=n-1$ divide by $z^{n-1}$ and write
$t=z/a$. The resulting factor satisfies
\[
       \frac{t+(n-2)t^{-1/(n-1)}}{n-1}
                      \ge 1+\frac{t-1}{(n-1)^2}
\]
by the tangent inequality at one. Multiplying the excess
by $c(n,n-1)=\binom n2$ proves \eqref{eq:stability}.
\end{proof}

\begin{lemma}[Two orders]\label{lem:twoorders}
For all $n\ge2$, $d\ge1$ and $0\le s\le d$ there is an
integrally closed monomial ideal with
\[
       L=A_d+A_s,\qquad e=d^n+s^n,\qquad
                A_j=\binom{j+n-1}{n}.
\]
\end{lemma}
\begin{proof}
Use monomials of exponents $u\ge0$ satisfying
\[
          |u|\ge d,\qquad
          |u|+\sum_{i=2}^n u_i\ge d+s.
\]
This polyhedron is integral. Indeed its vertices are
$(d+s)e_1$, $de_i$ and $(d-s)e_1+s e_i$ for $2\le i\le n$,
omitting repetitions and redundant points at the endpoints.
One sees this by using $u_1$ and $\sum_{i>1}u_i$ as
coordinates and distributing the second coordinate on
one axis at a time. Thus the ideal is integrally closed
with the indicated Newton polyhedron.

Besides the simplex $|u|<d$, the complement has one
part in $|u|\ge d$. Put $v_1=|u|-d$ and $v_i=u_i$
for $i>1$. The latter part becomes the simplex $v\ge0$,
$|v|<s$. The inverse has $u_1=d+v_1-\sum_{i>1}v_i\ge0$
since $s\le d$. This is a unimodular change of variables.
Counting lattice points and normalized volumes proves
the formulas.
\end{proof}

\section{The part of an ideal above its order}
\label{sec:res}

\subsection{A second scale for the colength inequality}

We estimate the additional colength beyond the order of an ideal
by studying its remaining standard monomials.

Let $I$ be primary for the maximal ideal of a regular local
ring $R$ of dimension $n\ge2$. Use the notation
\[
 r=n-1,\quad \alpha=r/n,\quad b=\binom n2,\quad
 L=\ell(R/I),\quad z=e(I)^{1/n},\quad a=\operatorname{ord}I .
\]
Write $A_j=\binom{j+n-1}{n}$, $F(y)=(P_n(y)-y^n)/n!$ and
\[
 t=L-A_a,\quad u=(n!t)^{1/n},\quad
 E=t-\frac{z^n-a^n}{n!},\qquad H=L-P_n(z)/n!.
\]
In particular $E-H=F(z)-F(a)$. All constants implicit in
this section depend only on $n$.

\begin{theorem}[Excess colength and its sharp small-scale bound]
\label{thm:res}
For every such $I$ one has
\begin{equation}\label{eq:res}
    t^\alpha\ll_n H,\qquad
    \dim_k\big(\mathfrak m^a/(I+\mathfrak m^{a+1})\big)
       \ll_n H,\qquad \mathfrak m^{a+\lceil C_n H\rceil}\subseteq I
\end{equation}
for a constant $C_n$, where $k$ is the residue field.
Let $\beta=1/\max(1,r-1)$. For $1\le u\le a$ there is the sharper estimate
\begin{equation}\label{eq:small}
 n!H\ \ge\ b u^r-O_n\left(u^{r-1}+u^r(u/a)^\beta\right).
\end{equation}
In particular, if $u\to\infty$ and $u/a\to0$,
then $n!H\ge(b-o(1))u^r$. The leading constant is sharp.
\end{theorem}

We record a comparison with an explicit constant,
\begin{equation}\label{eq:compare}
            H\le E\le(1+r^3)H,\qquad E-H\ll_n t/a.
\end{equation}
For $\lambda=\log(z/a)$, the ratio of the $j$th parenthesis
in \eqref{eq:expanded} to $z^j$ is
\[
 \frac{(n-j)e^{j\lambda/r}+(j-1)e^{-(n-j)\lambda/r}}r
                \ge 1+(n-j)\lambda/r^2.
\]
For $1\le j\le r$ one has
$1-e^{-j\lambda}\le j\lambda\le r(n-j)\lambda$.
Multiply by $c(n,j)z^j$ and sum to obtain
$F(z)-F(a)\le r^3 H$. The last estimate follows from
$F'(y)\ll_n y^{n-2}$ for $y\ge1$ and $z^n-a^n\le n!t$.

\subsection{Subtracting a simplex column by column}

Pass to ordinary initial forms and then to a monomial ideal,
preserving the Hilbert function and weakly increasing
multiplicity, as in \cite[Theorem~1.1]{LiLech}. A monomial
ideal may be transferred to characteristic zero since its
Hilbert function and all its power colengths are independent
of the field. Now take a generic initial ideal in characteristic
zero using graded reverse lexicographic order, $x_1>\cdots>x_n$.
Over an algebraically closed field of characteristic zero we can
instead take this generic initial ideal directly on the ordinary
initial forms, and will do so when a coordinate hyperplane matters. By Borel fixedness of generic initial
ideals \cite[Theorems~15.20 and~15.23]{Eis} the resulting
monomial ideal $M$ is strongly stable. In particular a factor
$x_n$ of a monomial in $M$ may be replaced by any $x_i$,
$i<n$. We have $x_1^a\in M$. Write $V_M=e(M)/n!$ and
$E_M=t-V_M+a^n/n!\le E$.

Use $x_n$ as height. For $v\in\mathbb R_{\ge0}^r$ write
$h(v)$ for the first height in the Newton polyhedron, and
for integral $v$ write $B(v)$ for the first height in $M$.
Put
\[
 h_0(v)=(a-|v|)_+,\quad g(v)=h(v)-h_0(v),\qquad
 G(v)=B(v)-h_0(v)\quad(v\ \mathrm{integral}),
\]
where $|v|=\sum v_i$. Both differences are nonnegative
and nonincreasing in each coordinate. For the continuous
assertion, any amount up to the available height can be
transferred to a horizontal coordinate within the polyhedron.
This follows first on integral generators by strong stability
and interpolation, then on the orthant translates and their
convex hull by distributing the amount among the summands.
Consequently $h(v+\lambda e_i)\le(h(v)-\lambda)_+$.
The discrete argument uses unit transfers. On $|v|\le a$
the function $g$ is convex, and $g(ae_1)=0$.

Consider the two lower sets in the nonnegative orthant
\[
 K=\{(v,w):0\le w<g(v)\},\qquad
 S=\{(v,j)\in\mathbb Z_{\ge0}^n: j<G(v)\}.
\]
Write $S^\square$ for the union of the half-open unit
boxes starting at $S$. Then
\begin{equation}\label{eq:mass}
  K\subseteq S^\square,\qquad
  |S|=t,\qquad |K|=V_M-a^n/n!,\qquad
  |S^\square\setminus K|=E_M ,
\end{equation}
using counting measure or volume according to the set.
The correspondence with standard monomials sends $(v,j)$
to $(v,h_0(v)+j)$. For $|v|\le a$ its total degree is $a+j$.

\begin{lemma}[Projections and translated orthants]\label{lem:shadow}
Let $\pi_i$ delete the $i$th coordinate.
For $i\le r$ one has $|\pi_i S|\le2E_M$, and
$|\pi_n S|\le (r+3)E_M$. More generally, for an integral
horizontal vector $c\ge0$ and $i\le r$,
\begin{equation}\label{eq:tail}
  \left|(S^\square\setminus K)\cap\{v\ge c\}\right|
       \ \ge\ \tfrac12\sum_{v\ge c,\ v_i=c_i}G(v).
\end{equation}
Here inequalities on vectors are coordinatewise.
\end{lemma}
\begin{proof}
Apply the positive interpolation of \cite[Theorem~3.1]{LiLech}
on the base orthant $v\ge c$. On a unit cube triangulate the
slabs between consecutive integral coordinate sums using their
vertices. These are cube corners, since two fractional entries
allow an opposite perturbation and exactly one fractional entry
cannot lie on an integral sum boundary. Interpolation bounds $h$
from above and reproduces $h_0$ exactly. Use identical translated
triangulations on all cubes. The integrated corner weights are
nonnegative and sum to one, with weight $1/2$ on the corners
having a specified coordinate zero, by affine exactness.
Thus each lattice point receives total weight at most one,
and at most $1/2$ on $v_i=c_i$. Replacing $h-h_0$ at lattice
points by $G$ proves \eqref{eq:tail}. Taking $c=0$ gives the
horizontal claims by lower closure.

For the last projection one needs the area of the support
of $g$. Inside the simplex $|v|\le a$, use rays starting
at $ae_1$. Along each ray $g$ is convex, nonnegative and
nondecreasing from zero. In each interval where
$k<g\le k+1$ for $k\ge0$ integral, write the radius
as $\rho_0+\lambda y$, $0<y<1$. Convexity gives
$\lceil g\rceil-g\ge1-y$ almost everywhere there. Against the
density $(\rho_0+\lambda y)^{r-1}$ the mean of $1-y$ is at least
$1/(r+1)$, since against $y^j$ it is $1/(j+2)$. Also
$\lceil g(v)\rceil\le G(\lfloor v\rfloor)$. Thus the inner
positive support has measure at most $r+1$ times the gap
integrated over that support. On the disjoint region where
$g(v)=0<G(\lfloor v\rfloor)$ the gap is at least one.

For fixed $v'=(v_2,\ldots,v_r)$ the portion outside the
simplex with $g>0$ has length in $v_1$ at most
$g((a-|v'|)_+,v')\le g(0,v')$, by the transfer inequality
for $h$. Its integrated measure is at most $|\pi_1 S|$.
This argument includes $r=1$ with a zero-dimensional base.
Together these estimates give
$|\pi_n S|\le(r+1)E_M+|\pi_1 S|$.
\end{proof}

By Loomis--Whitney \cite{LW}, $t^{n-1}\le\prod_i|\pi_i S|$, proving
the first bound in \eqref{eq:res}. A standard monomial
of degree $a$ contributes a distinct base point to $\pi_n S$.
Strong stability implies that if any monomial of degree
$j$ survives then $x_n^j$ survives. The extra height
$G(0)$ is at most $|\pi_1 S|$. This proves the other two
claims by invariance of the Hilbert function and Nakayama's
lemma. In particular an entire family can have a long
range of degrees above its order only at a definite cost
in the sharp colength inequality.

\subsection{Recovering convexity after a translation}

The complement of $K$ need not be convex across $|v|=a$.
We use a translation that removes this boundary while
preserving the difference of volumes in the required
direction. For a nonnegative integer $k$ put
\[
 K'=\{y\ge0:y+k{\bf1}\in K\},\qquad
 S'=\{\nu\in\mathbb Z_{\ge0}^n:\nu+k{\bf1}\in S\}.
\]
Call $k$ admissible if every point of $S$ whose
coordinates are all at least $k$ has each horizontal coordinate
strictly below $\lceil a/(2r)\rceil$. The corresponding part of
$K$ lies over $|v|<a$ for $a\ge 2r$, by
$K\subseteq S^\square$. For $a<2r$ we may take $k$ large enough
to empty both sets. When $r=1$, $g$ vanishes from $a$ onward
and we may simply use $k=0$ without the admissibility condition.

For $r\ge2$, $a\ge 2r$ one possible choice is
\begin{equation}\label{eq:cheaptrim}
           k=1+\left\lfloor(4r E_M/a)^{1/(r-1)}\right\rfloor.
\end{equation}
Indeed, if a horizontal coordinate is at least $a/(2r)$,
delete a \emph{different} horizontal coordinate. The box below
the projected point has at least $(a/(2r))k^{r-1}$ lattice
points, contradicting Lemma~\ref{lem:shadow}.

For the indicated choices with $K'$ nonempty,
its height is $(g(v+k{\bf1})-k)_+$ on the translated
simplex and is zero on and beyond the outer face. This height
is convex on the whole orthant. Along any segment leaving the
simplex a nonnegative convex function reaching zero at the
boundary extends convexly by zero. The complement of $K'$ in the
orthant is thus a closed convex upper set.

The lattice points outside $S'$ define a monomial ideal
$N$. Its Newton polyhedron is contained in that upper
set, since $K'\subseteq(S')^\square$ and every lattice
point of $K'$ belongs to $S'$. Consequently
\begin{equation}\label{eq:trim}
 \begin{aligned}
 &|K'|\ge t-O_n((1+k)E_M),\qquad e(N)/n!\ge |K'|,\\
 &E\ge E_M\ge |S'|-|K'|
           \ge F\big((n!|K'|)^{1/n}\big).
 \end{aligned}
\end{equation}
The first estimate follows by deleting $k$ layers in
each coordinate using Lemma~\ref{lem:shadow}. The
second line uses the integer translation, which restricts
the two sets in \eqref{eq:mass} to the same suborthant,
and \cite[Theorem~1.1]{LiLech}. For $S'$ empty interpret
the volume and the multiplicity as zero.

\begin{proof}[Completion of Theorem~\ref{thm:res}]
The case $a<2r$ is absorbed by the error in \eqref{eq:small}.
We can assume $E\le 2b u^r/n!$, since $E-H\ll_n t/a$.
From \eqref{eq:trim}, using
$1-y^\alpha\le1-y$ on $[0,1]$, we obtain
\[
          n!E\ge b u^r-O_n((1+k)u^{r-1}).
\]
As $k\ll_n1+u(u/a)^\beta$ this yields \eqref{eq:small}
after subtracting $n!(E-H)$. For sharpness take the two
orders in Lemma~\ref{lem:twoorders}, with $d=a$ and
$s\to\infty$, $s=o(a)$. Here $t=A_s$, $u=s+O_n(1)$ and
$E=F(s)$.
\end{proof}

\subsection{Rigidity of the remaining Hilbert function}

For $1\le u\le a$ write
\[
 \eta=\frac{(n!H-bu^r)_+}{u^r}+\frac1u+(u/a)^\beta.
\]
\begin{theorem}\label{thm:profile}
With $h_j$ the degree $j$ Hilbert function of
$\operatorname{gr}_{\mathfrak m}(R/I)$, one has
\begin{equation}\label{eq:profile}
       \sum_{j\ge0}\left|h_{a+j}
                -\frac{(u-j)_+^r}{r!}\right|\ll_n t\eta .
\end{equation}

Suppose $u\to\infty$, $u=o(a)$ and $n!H=(b+o(1))u^r$.
Then the left side is $o(t)$, and for each fixed $0\le\theta\le1$
the proportion in degrees at least $a+\lceil\theta u\rceil$
satisfies
\[
         \frac1t\sum_{j\ge\lceil\theta u\rceil} h_{a+j}
                              \longrightarrow (1-\theta)^n .
\]
\end{theorem}
\begin{proof}
If $\eta$ is bounded below, both masses are $O_n(t)$.
Otherwise take $\eta$ sufficiently small depending on $n$. By
\eqref{eq:compare} we have $n!E\le(b+O_n(\eta))u^r$ and the
above choice has $1+k\ll_n\eta u$. Thus \eqref{eq:trim}
gives $|K'|\ge t(1-O_n(\eta))$. Write $z'=e(N)^{1/n}$.
Since $n!|K'|\le(z')^n\le n!|S'|\le n!t$, we have
$z'/u=1+O_n(\eta)$. Also
\[
          0\le |S'|-P_n(z')/n!\le E-F(z')\ll_n\eta u^r .
\]
Theorem~\ref{thm:order} gives $\ord N\ge u(1-O_n(\eta))$.
Hence $S'\subseteq S$ contains the lattice simplex below an
integer $s\le u$ with $u-s=O_n(u\eta)$. On this simplex the
last coordinate $j$ corresponds to degree $a+j$. The two sets
$S$ and $\{|\nu|<u\}$ differ in $O_n(t\eta)$ lattice points,
by counting the inner simplex. Replacing the simplex slice
counts by $(u-j)_+^r/r!$ costs $O_n(u^r)$ in total. This proves
the estimate. The tail fraction follows by integration.
\end{proof}

\section{Families of ideals and polynomial systems}\label{sec:incidence}

Here and in the dimension estimates we use complex varieties.
We pass to an algebraically closed coefficient field $K$ containing
the function fields in question at geometric generic points and write
$R=K[[x_1,\ldots,x_n]]$. A family $T$ of colength $L$ ideals means
an irreducible locally closed subvariety of the Grassmannian
of subspaces of $R/\mathfrak m^L$ defined over $\mathbb C$, stable
under the action of the variables. We require that its geometric
generic ideal $J$ be integrally closed. Write $D=\dim T$.
Every ideal of colength $L$ contains $\mathfrak m^L$.
All finite-colength ideals in the proof may thus be represented
in polynomial local rings before completion. We use the reduction
and integral closure criteria of \cite{SH}. In particular $n$
general elements of $J$ generate a reduction. One may compute a
closure after extension of the algebraically closed coefficient
field. Indeed on a log resolution the closure is obtained by
pushing forward the invertible transform. The divisor conditions
commute with extension of the field, and the finite-length
quotient is unchanged by completion. Throughout, general elements
are general linear combinations of a basis of the ideal modulo
a sufficiently high power of $\mathfrak m$, lifted to polynomials.
The cutoff can always be increased for any finite set of tests.

\subsection{One target direction}

\begin{lemma}\label{lem:tangent}
Let $F$ be the geometric generic point of an irreducible family of $n$ polynomials
with an isolated common zero at the origin. For a general
constant vector $v\in\mathbb C^n$, if $gv$ is tangent to
the family at $F$, then $g\in\overline{(F)}$.
\end{lemma}
\begin{proof}
We work in the coefficient space of this family, over an algebraically
closed extension $K$ of its function field. Put $I=(F)$ and $b=\ell(R/I)$. The map $A=K[[y_1,\ldots,y_n]]\to R$
sending $y_i$ to $F_i$ makes $R$ a free $A$-module of rank $b$.
Indeed, lifts of a basis of $R/I$ span by completeness, and their
independence follows from the polynomial description of the associated
graded ring for the parameter sequence $F$.

Choose algebraically independent $z_i$ over $K$. The substitution
$y_i=tz_i$ preserves order. After extending scalars to an algebraic
closure of $K(z)((t))$ there are $b$ distinct branches $x(t)$, by
separability. We view them as Puiseux series over $\overline{K(z)}$.
Their coordinates have positive valuation since the closed fibre is
supported at the origin. On each branch put $m=\min_i\operatorname{ord}_t x_i(t)$.
Differentiating $F(x(t))=tz$ gives $J_Fx'=z$. The Jacobian is
invertible on this fibre. Its determinant is nonzero by algebraic
independence in characteristic zero, and every nonzero element of
$R$ is invertible after base change to $\operatorname{Frac}(A)$.
Thus the minimum valuation of an entry of $J_F^{-1}$ is at most
$m-1$. A general $v\in\mathbb C^n$ attains this minimum in
$J_F^{-1}v$ on every branch, as only finitely many proper linear
conditions must be avoided.

A tangent vector $gv$ at the generic point is represented by a
$\mathbb C$-derivation $\partial$ of the coefficient field. Extend it
across a transcendence basis and then algebraically, fixing $z$,
and act on series coefficient by coefficient. It cannot lower orders.
Since $\partial x=-g(x)J_F^{-1}v$, we obtain
$\operatorname{ord}_t g(x(t))\ge1$ on every branch. Indeed $\partial x$ has every entry of order at least $m$,
while the minimum order in $J_F^{-1}v$ is at most $m-1$.
The coefficient of degree $b-j$ in the characteristic polynomial of multiplication
by $g$ therefore lies in $(y)^j$, as can be tested after substitution.
The characteristic equation proves integral dependence over $I$.
\end{proof}

\subsection{The incidence formula}

Fix $m=n+p\ge n$ and $q\ge0$. For now take a common degree
bound $N\ge q+1$ and all $m$-tuples of polynomials in $n$ variables
of degree at most $N$ vanishing at zero. In this affine coefficient
space let the cost of a family be its codimension. We consider
irreducible locally closed families. For each family the multiplicity
means the Hilbert--Samuel multiplicity of its geometric generic
ideal at zero, taken to be infinite if this ideal is not primary.

\begin{proposition}\label{prop:envelope}
The maximum at cost at most $q$ is finite, independent of $N$ in
the stated range, and given by
\begin{equation}\label{eq:envelope}
 M_p(n,q)=\max_T\{e(J):m(L-1)-D\le q\}.
\end{equation}
In every such ideal family, $D\le(n-1)(L-1)$.
\end{proposition}

\begin{proof}
First consider an ideal family without a cost restriction.
In any degree bound at least $L$, membership of a vanishing
row in $J$ costs $L-1$ conditions and the allowed rows span
$J/\mathfrak mJ$. The incidence is a vector bundle over a dense
open set. General rows form a reduction, so their integral closure
recovers $J$. Projection to the rows is generically finite. Indeed
the recovered closure over the algebraic closure of the image field
already determines the ideal and its point in the Grassmannian.
The projected cost is therefore $m(L-1)-D$.

Take $m=n$ in this incidence. By generic smoothness, the tangent
space of the projected family, modulo independent variations of
the rows in $J$, maps by reduction modulo $J$ to a space
\[
          U\subseteq(\mathfrak m/J)^n,\qquad \dim U=D .
\]
The independent variations exhaust the kernel. If $vg$ modulo $J$
lies in $U$, lift $g$ to a vanishing polynomial of the allowed
degree and subtract independent row variations so $vg$ itself
is tangent. Lemma~\ref{lem:tangent} shows that for general $v$
the resulting class is zero. Projection along $v$ embeds $U$
in $n-1$ copies of $\mathfrak m/J$. This proves the dimension
bound. In particular $m(L-1)-D\ge(p+1)(L-1)$, so each ideal family
on the right of \eqref{eq:envelope} has $L\le q+1$ and the
incidence works at degree $N$.

Conversely project an arbitrary family of cost at most $q$ to
its first $n$ rows. Its image has codimension at most $q$.
The generic rows form a system of parameters. Otherwise take
the first row that fails to increase the height. It must vanish
identically on a positive-dimensional irreducible component through
zero cut out by the preceding regular sequence. There are finitely
many such components over the algebraic closure of the preceding
coefficient field. On each, a nonconstant linear coordinate and its
first $N$ positive powers impose $N$ independent linear conditions
on the new row. This would force codimension at least $N>q$.

On the projected family, restricting the tangent conditions to
variations $vg$ imposes at most $q$ linear conditions. By
Lemma~\ref{lem:tangent} the span of the vanishing polynomials
of degree at most $N$ modulo the closure of the first $n$ rows
has dimension at most $q$. This also holds modulo the closure $J$
of all $m$ rows. Starting with the constants, the successive
spans by degree increase strictly until they span $R/J$,
since stabilization gives a space stable under all the variables.
Thus $L\le q+1$. Take the closure of the point $J$ over the
constants in the Grassmannian, with its reduced structure.
The generic system belongs to the resulting incidence.
Its cost is at least $m(L-1)-D$, and its multiplicity equals
$e(J)$ by invariance under integral closure. This gives the other
inequality. Finiteness follows from $e(J)\le n!L$.
\end{proof}

We call $J$ the generic closure of the original system.
In particular the incidence at a maximizing ideal family can
always be taken in arbitrarily high degree.

\section{Simultaneous variations of integrally closed ideals}
\label{sec:flag}

Continue with the geometric generic ideal $J$ in Section~\ref{sec:incidence}.
Write $r=n-1$, $e=e(J)$, $V=e/n!$, $z=e^{1/n}$,
$a=\operatorname{ord}J$, and $L=l(J)$. As in Section~\ref{sec:res}, put
$t=L-A_a$, $E=t-(e-a^n)/n!$ and $H=L-P_n(z)/n!$,
so $H\le E\ll_n H$. Use $\mathcal J$ to denote
a multiplier ideal on a smooth ambient space. We apply the
log resolution formula \cite[Chapter~9]{LazII} to a polynomial
model and complete. At an exceptional divisor of discrepancy $c$
the required order of an element of $\mathcal J(B)$ is at least
$v(B)-c$ on a log resolution of $B$. These characteristic zero
statements apply over $K$ by descent of the finite resolution data
and extension of scalars. A coefficient derivation means a
derivation of $K$ over $\mathbb C$ fixing the variables and acting
coefficientwise on series. We will use the tangent space $U$
in the proof of Proposition~\ref{prop:envelope}. The determinant
below involves only one inverse Jacobian, independently of its size.

\subsection{A determinant on a resolution}

Let $\mathfrak m$ be the maximal ideal. For $k$ polynomials
$f_i\in J$ and $k$ coefficient derivations $\partial_j$, one has
\begin{equation}\label{eq:wedge}
           \det(\partial_j f_i)_{i,j=1}^k
                    \in\mathcal J(J^k\mathfrak m^r),
                          \qquad 1\le k\le n.
\end{equation}
Here the argument denotes the product of the two ideals
with the indicated powers.

\begin{proof}
Resolve $J$ and $\mathfrak m$ together, with the map
an isomorphism away from the origin. At a smooth $K$-point on one exceptional divisor,
away from the others, take a local
parameter $u_1$ for that divisor, complete it to coordinates
$u$ and write $x=X(u)$ in the completed local ring. Coefficient
derivations on this chart fix the $u_i$.
Put $d=v(J)$, $t=v(\mathfrak m)\ge1$ and
$c=v(\det X_u)$, where $v$ is order along the divisor.
Use the matrix
\[
        B=X_u\,\operatorname{diag}(u_1,1,\ldots,1).
\]
All its entries have order at least $t$ and its determinant
has order $c+1$, so $c+1\ge nt$. Let $P$ have entries
$\partial_j(f_i(X))$, let $H$ consist of the derivatives of
$f_i(X)$ in the directions $u_1\partial_{u_1},\partial_{u_2},
\ldots,\partial_{u_n}$, and put $N=(\partial_j X_i)$.
The orders of entries are at least $d,d,t$, respectively.
The chain rule gives the matrix of interest as
$P-HB^{-1}N$. Each minor of size $h>0$ of $B^{-1}$ has
order at least $(n-h)t-c-1$ by the complementary minor
formula. On expanding the determinant by columns and then
by minors, a term using $h$ columns of $HB^{-1}N$ thus has
order at least
\[
           (k-h)d+hd+(n-h)t-c-1+ht
                    =kd+nt-c-1\ \ge\ kd+rt-c .
\]
For $h=0$ the same final bound follows from $c+1\ge nt$.
This is the multiplier ideal test. The argument works also
for a minor of a larger matrix, using only the rows and
derivations occurring in that minor.
\end{proof}

\begin{lemma}[Successive projections]\label{lem:flag}
There exist ideals $J\subseteq I_i\subseteq\mathfrak m^a$
for $1\le i\le r$ with
\begin{equation}\label{eq:flag}
         \sum_{i=1}^r l(I_i)\le rL-D,\qquad
         P:=I_1\cdots I_r\subseteq\mathcal J(J^r\mathfrak m^r).
\end{equation}
\end{lemma}
\begin{proof}
Use the space $U$ in the proof of Proposition~\ref{prop:envelope}.
Change the rows by a constant invertible matrix so that
projection onto the first $r$ rows is injective on $U$.
For each $i$ project onto row $i$ the subspace whose first
$i-1$ rows vanish modulo $J$. The dimensions of the
resulting scalar spaces sum to $D$ by taking successive
kernels. Lift bases to actual tangent vectors. Subtract
independent variations of rows in $J$ so the earlier
entries are identically zero as polynomials. Each such
tangent vector is still obtained by a coefficient derivation.
Every component has order at least $a$.

Generate $I_i$ by $J$ and the lifted entries in position
$i$. This gives the colength bound even if the scalar
spaces were not ideals. Include generators of $J$ via
the free row variations, taking the initial degree bound
large enough. Any product of one generator from each list
is the determinant of a triangular array of these first
$r$ rows, so \eqref{eq:wedge} applies.
\end{proof}

\subsection{Reading the product in the powers of a reduction}

Take a general reduction $Q$ of $J$ by $n$ elements.
For a general linear form $x$ and $1\le s\le r$ define
\[
 X_s=l(Q+J^s),\qquad Y_s=l\big(Q+(J^s:x^r)\big),\qquad
                 w_s=\binom{n+s-2}{s-1}.
\]
In particular $Y_s\le X_s$. One may take $Q$ general
independently of the rows used to define the $I_i$.

\begin{proposition}[Product and reduction]\label{prop:product}
One has
\begin{equation}\label{eq:product}
     \boxed{\quad
       \sum_{s=1}^r w_s(e-Y_s)\le l(P)
              \le r^r(rL-D)-\big(r^n A_a-A_{ra}\big),
       \qquad A_j=\binom{j+n-1}{n}.\quad}
\end{equation}
The lower bound also holds with $X_s$ in place of $Y_s$.
\end{proposition}
\begin{proof}
For $g\in(J^s:x^r)$ one has $v(g)\ge s v(J)-r v(\mathfrak m)$
at every divisor of the chosen resolution at which
$v(x)=v(\mathfrak m)$. This equality holds simultaneously
by the general choice of $x$. Consequently
\[
       gP\subseteq\mathcal J(J^{r+s})
          =\mathcal J(Q^{n+s-1})\subseteq Q^s
\]
by \eqref{eq:flag}, equality of the multiplier ideals for
$J$ and its reduction $Q$ at each given exponent (their
pullbacks have the same orders), and $s$ applications of Skoda's
theorem \cite[Theorem~3.13]{Laz}. The divisor test here
is on a fixed simultaneous resolution, which need not
resolve $g$. Filtering $R/P$ by the powers of $Q$, look
at degree $s-1$. Before quotienting, this degree is free
of rank $w_s$ over $R/Q$ since $Q$ is generated by a
regular sequence. A vector removed by $P$ has a representative
in $P\cap Q^{s-1}$. Each of its coefficients modulo $Q$
is killed by the image of $(J^s:x^r)$. In the Gorenstein
ring $R/Q$ this annihilator has length $Y_s$ by duality.
Hence at least $w_s(e-Y_s)$ dimensions remain in this
degree. Adding these contributions gives the lower bound.

For the upper bound we prove the following product estimate
in dimension $n$. For $b$ primary ideals $B_i$ contained in
$\mathfrak m^a$ we have
\begin{equation}\label{eq:round}
       l(B_1\cdots B_b)-A_{ba}
                     \le b^{n-1}\sum_{i=1}^b(l(B_i)-A_a).
\end{equation}
It suffices to use simultaneous monomial initial ideals
in a degree order. They preserve the indicated order bound
and colengths and their product is contained in the initial
ideal of the product. Use one coordinate as height, with
column functions $H_i(v)$ for $v\in\mathbb Z_{\ge0}^{n-1}$.
Write a base point as $bv+\beta$, $0\le\beta_j<b$.
Choose $b$ zero-one vectors $u_i$ summing to $\beta$ so
that their sizes differ by at most one. To do this, distribute
$\beta_j$ consecutive copies of index $j$ cyclically among
$b$ slots, resuming where the preceding index ended.
The product height is at most $\sum_i H_i(v+u_i)$, also
after any permutation of the slots.
For the reference height $H_*(v)=(a-|v|)_+$ one has exactly
\[
                 \sum_i H_*(v+u_i)=(ba-|bv+\beta|)_+,
\]
since the two possible sizes are consecutive integers.
Subtract this identity, average over slot permutations
and sum over $v,\beta$. For each fixed slot and shift,
summing the nonnegative difference $H_i-H_*$ over a
translated orthant gives at most $l(B_i)-A_a$.
The slots for each $\beta$ can be fixed independently
of $v$. There are
$b^{n-1}$ residue vectors. This proves \eqref{eq:round}.
Apply it to the $I_i$ of Lemma~\ref{lem:flag}.
\end{proof}

\section{Lengths in partial reductions}\label{sec:layers}

\subsection{Specialization and normal powers}

We will repeatedly use an elementary specialization rule.
Given an ideal $J$ and a monomial initial ideal $M$ obtained
by first taking ordinary initial forms and then a monomial
degeneration, let $Q_i(J)$ denote $i$ general elements of $J$.
For $j\ge1$,
\begin{equation}\label{eq:semi}
 l(J^j+Q_i(J))\le l(M^j+Q_i(M)).
\end{equation}
The same rule holds on adding a fixed monomial ideal to both
sides for degenerations preserving it. Work in jets of order
larger than $jL$ and lift a basis of the special subspace to
a local basis for the vector bundle of subspaces in the flat
degeneration. The ideal generated by products of $j$ basis
elements and by $i$ general linear combinations is the image of a
matrix, including the relevant monomial multiples. Any nonzero
minor for general combinations on the special fibre remains
nonzero on the generic fibre. The two degenerations used here
are realized by diagonal weights on a finite jet space.

\begin{lemma}\label{lem:normal}
For a primary monomial ideal $M$ in $n$ variables put
$H_M(j)=l(\overline{M^j})$ for $j>0$ and $H_M(j)=0$ otherwise.
For $i\le n$ general elements $Q_i$ of $M$ one has
\[
 l(Q_i+\overline{M^j})=\sum_{k=0}^{j-1}(-1)^k\binom ik H_M(j-k)
 \qquad(j\ge1).
\]
\end{lemma}
\begin{proof}

Write $P$ for the Newton polyhedron of $M$ and complete
the chosen $i$ elements to a general $n$-generated reduction
$Q_M$. Write $F_s=\overline{M^s}$ for $s>0$ and $F_s=R$ for
$s\le0$. The associated graded ring
$\bigoplus_{s\ge0}F_s/F_{s+1}$ is Cohen--Macaulay.
Indeed before completion the extended algebra
$\bigoplus_{s\in\mathbb Z}F_s t^s$ over the polynomial
ring is the semigroup ring of all lattice points in the
cone generated by $(e_i,0)$, $(0,-1)$ and $(\beta,1)$
for the generator exponents $\beta$ of $M$. The claim
about the lattice points follows from $sP$ for $s>0$.
The semigroup is finitely generated and normal, so
Hochster's theorem applies \cite[Chapter~6]{BH}.
Quotient by the nonzerodivisor $t^{-1}$. The resulting
graded pieces have finite length and are unchanged by
localization at the origin and completion.

The initial classes of the $n$ generators of $Q_M$ in
degree one are a parameter sequence on the graded ring.
Indeed the normal Rees algebra is finite over the Rees
algebra of $M$ by finite generation and integrality,
and the latter is finite over that of $Q_M$. Hence
$F_s=Q_M F_{s-1}$ for large $s$. The graded ring has
dimension $n$ and these parameters are a regular sequence.
For a regular initial class of degree one, multiplication
raises the filtration order of every nonzero element
by exactly one. Thus passing to the quotient by the
corresponding element induces the graded quotient by
its initial class. Iterate this observation with the
induced filtrations. Taking successive differences of the length function gives
the formula, since each regular class multiplies the
series of graded lengths by $1-z$.
\end{proof}

\subsection{Colengths after imposing part of a reduction}

For integers $t\ge1$, $0\le h\le d$ introduce the numbers
\[
 B(d,h,t)=\sum_{0\le i<t}(-1)^i\binom hi(t-i)^d,\qquad
 C(d,h,t)=\sum_{\substack{0\le i<t\\ i\ \mathrm{even}}}
                         \binom hi(t-i)^d .
\]
Set both to zero for $t\le0$, and use the same finite sums
when $h>d$. Write $A_j^{(d)}=\binom{j+d-1}d$ for $j\ge0$.
Thus $A_j=A_j^{(n)}$.

\begin{lemma}\label{lem:partial}
Let $I$ be a primary ideal of colength $l$ in $d$ power
series variables, and let $Q_h$ consist of $h\le d$ general
elements of $I$. There exists a monomial initial ideal $M$
of $I$ such that for $H(j)=l(\overline{M^j})$, $H(0)=0$,
\begin{equation}\label{eq:partial}
   l(Q_h+I^t)
       \le l(M^t)+\sum_{1\le i<t}(-1)^i\binom hi H(t-i).
\end{equation}
If $I$ has order $a$, $v=e(I)/d!$, and
$E_I=l-v-(A_a^{(d)}-a^d/d!)$, then $E_I\ge0$ and
\begin{equation}\label{eq:partialfine}
 \begin{split}
 l(Q_h+I^t)\le{}& B(d,h,t)v+C(d,h,t)E_I\\
 &+\sum_{0\le i<t}(-1)^i\binom hi
 \left(A_{(t-i)a}^{(d)}-\frac{((t-i)a)^d}{d!}\right).
 \end{split}
\end{equation}
\end{lemma}
\begin{proof}
Take a degree-compatible monomial initial ideal. The matrix
specialization in \eqref{eq:semi} applies with $h$ general
elements and power $t$. In the monomial special fibre first
replace the ordinary power by its integral closure. The
increase on going back is at most $l(M^t)-H(t)$. The regular
sequence argument of Lemma~\ref{lem:normal} with only
the first $h$ initial classes gives the alternating sum of
$H(t-i)$ starting at $i=0$. This proves \eqref{eq:partial}.

Write $v_M=e(M)/d!\ge v$. Put
$F_d(y)=P_d(y)/d!-y^d/d!$. This polynomial is nondecreasing
on $y\ge0$, and $v\ge a^d/d!$. \cite[Theorem~1.1]{LiLech}
and \eqref{eq:round} give the narrower interval
\[
        j^d v+F_d(ja)
          \ \le\ H(j)\ \le\ l(M^j)
          \ \le\ j^d v+F_d(ja)+j^d E_I .
\]
For the left endpoint use $e(\overline{M^j})=j^d e(M)$.
The same theorem gives $E_I\ge0$. This proves
\eqref{eq:partialfine}.
\end{proof}

\subsection{Cancellation of the terms in the multiplicity}

Keep $r=n-1$ and $w_s$ from Proposition~\ref{prop:product}.
Put $b_s=B(n,n,s)$ and $C_s=C(n,n,s)$. We use
\begin{equation}\label{eq:cancellation}
    \sum_{s=1}^r w_s(n!-b_s)=r^n .
\end{equation}
Indeed $b_s/n!$ is the volume of the part of the unit
$n$-cube with coordinate sum at most $s$, by inclusion and
exclusion. Thus $n!-b_s=b_{n-s}$ by reflection. Reversing the
indices gives the coefficient of $u^r$ in
$(1-u)^{-n}(1-u)^n\sum_{j\ge1} j^n u^j$.

\subsection{The correction for a colon}
Inside $R/J^s$ take the submodule $B=(Q+J^s)/J^s$.

The image of the kernel of multiplication by $x^r$
in the quotient by $B$ has length $X_s-Y_s$. A linear
endomorphism of a finite length module has kernel and
cokernel of equal length, so
\begin{equation}\label{eq:kernel}
       X_s-Y_s=l(J^s+(x^r))-\ell(B/x^rB).
\end{equation}

Order the generators of $Q$ and denote the first $i$
by $Q_i$, including $Q_0=0$. Filter $B/x^rB$ by the
images of these generators. The next cyclic quotient
is killed by $J^{s-1}$, $Q_i$ and $x^r$, as follows
by multiplying the next generator by each of these.
Thus
\[
 \ell(B/x^r B)\le \sum_{i=0}^{n-1}l(J^{s-1}+Q_i+(x^r)),
\]
with zero right side for $s=1$.

\section{A dimension bound vanishing on the equality locus}
\label{sec:dim}

\subsection{The estimate without an additive error}

Return to the complex ideal families of Section~\ref{sec:flag}.
Use the preceding notation for the generic ideal $J$ and
write $D=\dim T$. We compare the lengths in Proposition~\ref{prop:product}
with the corresponding lengths for the power $\mathfrak m^a$.

Put $K_n=r+3$ and define
\[
  G_s=\sum_{\substack{0\le k<s-1\\ k\ \mathrm{even}}}
       \binom{n}{k+1}(s-1-k)^r,\qquad
  C(n)=(1+r^3)\left(r+\frac1{r^r}
       \sum_{s=1}^r w_s(C_s+rK_nG_s)\right).
\]
\begin{theorem}\label{thm:dim}
For a family of ideals as in Section~\ref{sec:incidence},
\begin{equation}\label{eq:dim}
        \boxed{\quad D\le C(n)\left(L-\frac{P_n(e(J)^{1/n})}{n!}
                                                   \right).\quad}
\end{equation}
In particular one may take $C(2)=4$ and $C(3)=1107/4$.
\end{theorem}

The estimate is uniform in the order. The proof compares each
filtered length to its value on a power, including when the power
is smaller than the filtration step. We improve the plane constant
in Corollary~\ref{c:optimal}.

\subsection{A section with a power of its equation}

Let $x$ be a general linear form and let $Q_i$ consist
of $i\le r$ general generators of a reduction of $J$.
A star on a length will denote the model $J_*=\mathfrak m^a$,
$Q_{i,*}=(y_1^a,\ldots,y_i^a)$ for $i\le r$ and
$Q_*=(y_1^a,\ldots,y_r^a,x^a)$, in coordinates
$y_1,\ldots,y_r,x$. We claim that for $1\le j\le r$
\begin{equation}\label{eq:thick}
 l(J^j+Q_i+(x^r))\le
       l(J_*^j+Q_{i,*}+(x^r))
       +rK_n E\!\!\sum_{\substack{0\le k< j\\k\ \mathrm{even}}}
                    \binom ik(j-k)^r.
\end{equation}
For $j=0$ both lengths are zero. In this argument set
$A_v^{(r)}=0$ for $v\le0$.

Choose generic coordinates with $x$ last and take the ordinary
initial forms of $J$, followed directly by their reverse
lexicographic generic initial ideal $M$. Both degenerations
are diagonal in the chosen coordinates and preserve $(x^r)$.
The choice is simultaneous with the generality of $x$, since
the required nonempty open sets of coordinate frames intersect.
By \eqref{eq:semi} we may bound the original length from above
on $M$ with the corresponding general elements.

In the ring of the $y$ variables write $B$ for the image
of $M$ modulo $x$. For $0\le h<r$ let $B_{j,h}$ be the
monomial ideal of $y^\beta$ with $x^h y^\beta\in M^j$.
Write $F_v=\overline{B^{v/a}}$ for the monomial ideal of
lattice points in $v/a$ times the Newton polyhedron of $B$ for
$v>0$ and set $F_v=K[[y_1,\ldots,y_r]]$ for $v\le0$. We have
\begin{equation}\label{eq:slice}
 \begin{split}
 B_{j,h}&\subseteq F_{ja-h}\subseteq(y)^{(ja-h)_+},\\
 A_{ja-h}^{(r)}&\le l(F_{ja-h})\le l(B_{j,h})
                         \le A_{ja-h}^{(r)}+K_n j^r E .
 \end{split}
\end{equation}
For $ja>h$ and $y^\gamma\in B_{j,h}$, strong stability gives
$y^\gamma(y)^h\subset B^j$. Since $|\gamma|\ge ja-h$, the vector
$\frac{ja}{ja-h}\gamma$ dominates a point of
$\gamma+\{u\ge0:|u|=h\}$ and belongs to $j$ times the Newton
polyhedron of $B$. For $ja\le h$ the inclusions are automatic.

Suppose $x^h y^\gamma\notin M^j$ with $|\gamma|+h\ge ja$.
Distribute all units of the exponent $(\gamma,h)$ cyclically
among $j$ slots, continuing the cycle from one coordinate to the
next. Every slot has total degree at least $a$, and at least one
slot is outside $M$. Its horizontal vector belongs to $\pi_n S$
in the notation of Lemma~\ref{lem:shadow} and dominates
$\lfloor\gamma/j\rfloor$. This projection is a lower set of
size at most $K_n E_M\le K_n E$. Each floor has at most $j^r$
preimages, proving the length bound.

Filter the special quotient by powers of $x$ up to $r-1$.
The length of layer $h$ is bounded above by
$l(B_{j,h}+Q'_i)$, where $Q'_i$ consists of $i$ general
elements of $B$. Replacing $B_{j,h}$ by $F_{ja-h}$ and adding back the difference of
their colengths gives the upper bound
\[
 l(B_{j,h})-l(F_{ja-h})+l(Q'_i+F_{ja-h})
   = l(B_{j,h})+\sum_{k=1}^{j-1}(-1)^k\binom ik l(F_{(j-k)a-h}).
\]
For clarity, take the filtration indexed by integers $v$,
with terms $\overline{B^{v/a}}$ for $v>0$ and the unit
ideal for $v\le0$. Before completion its extended algebra is again the normal
semigroup ring of the lattice points of the corresponding
cone, as in Lemma~\ref{lem:normal}. Its associated
graded ring is Cohen--Macaulay by the same argument.
The algebra in nonnegative degrees is finite over the
Rees algebra of $B$ placed in degrees divisible by $a$. Each monomial has a positive power in that algebra by
clearing rational convex combinations, and the cone
semigroup is finitely generated. Finiteness over the Rees algebra passes
to the completed base by flatness. It is the pieces
$F_v/F_{v+1}$ of the associated graded ring that have finite
length. For a general reduction $Q'$ of $B$ the same finiteness
over its Rees algebra gives $F_v=Q'F_{v-a}$ for all large $v$.
Thus the initial classes of the reduction are parameters of
degree $a$ and form a regular sequence. Taking $i$ differences of step
$a$ at index $ja-h$ proves the displayed formula.

For the full model $M_*=(y_1,\ldots,y_r,x)^a$ one has
$B_{j,h,*}=F_{ja-h,*}=(y)^{(ja-h)_+}$. The pure powers
$y_1^a,\ldots,y_i^a$ give the same difference formula.
The model layers are exact since these $i$ generators involve
only $y$. In the upper bound for the actual ideal, only the even
indices, including zero, can increase the result relative
to the model, by \eqref{eq:slice}. Sum over $0\le h<r$
to get \eqref{eq:thick}.

\subsection{Exact cancellation in the reference complete intersection}

\begin{proof}[Completion of Theorem~\ref{thm:dim}]
For $X_s,Y_s,b_s,w_s$
use Sections~\ref{sec:flag} and~\ref{sec:layers}.
Put $V_*=a^n/n!$. Equation~\eqref{eq:partialfine}
gives exactly
\[
              X_s\le X_{s,*}+b_s(V-V_*)+C_s E,
              \qquad V=e(J)/n!.
\]
By \eqref{eq:kernel}, the filtration by the ordered
generators of $Q$ and \eqref{eq:thick}, we get
\[
 Y_s\le X_s-l(\mathfrak m^{sa}+(x^r))+
       \sum_{i=0}^{n-1}l(J_*^{s-1}+Q_{i,*}+(x^r))+rK_nG_s E.
\]
Here $J^s\subseteq\mathfrak m^{sa}$ and we summed
$\binom ik$ over $0\le i\le n-1$ to get $\binom n{k+1}$.
The model corrections to $X_s$ equal $Y_{s,*}-X_{s,*}$.
Indeed $X_{s,*}-Y_{s,*}$ counts monomials of degrees
$(sa-r)_+,\ldots,sa-1$ with each exponent below $a$.
Inclusion and exclusion gives
\[
  \sum_{k=0}^{s-1}(-1)^k\binom nk
                         l(\mathfrak m^{(s-k)a}+(x^r)),
\]
by counting all monomials in the corresponding shifted
degree intervals. More explicitly, put
$U_v=l(\mathfrak m^{va}+(x^r))$ for $v\ge0$. Excluding
exponents at least $a$ among the first $i$ variables gives
\[
 l(J_*^{s-1}+Q_{i,*}+(x^r))=
       \sum_{k=0}^{s-2}(-1)^k\binom ik U_{s-1-k}.
\]
Summing over $i$ and subtracting $U_s$ gives the stated
correction, also when $s=1$ by the empty sum convention.

Finally, reflection in the box of exponents $0,\ldots,a-1$
gives $a^n-Y_{s,*}=X_{n-s,*}$. Therefore
\[
            \sum_{s=1}^r w_s(a^n-Y_{s,*})=A_{ra}.
\]
One can also see this by classifying the monomials of
degree below $ra$ by the sum $s-1$ of their exponents
after division by $a$ and rounding down. There are $w_s$
choices for the quotients, and $X_{n-s,*}$ choices for
the remainders. Using \eqref{eq:cancellation} in
\eqref{eq:product} now yields
\[
 A_{ra}+r^n(V-V_*)-E\sum_{s=1}^r w_s(C_s+rK_nG_s)
       \le l(P)\le A_{ra}+r^n(L-A_a)-r^rD.
\]
Rearrange, using $L-A_a-(V-V_*)=E$ and \eqref{eq:compare}.
This gives the stated constant.
\end{proof}

In particular, for $m\ge n$ with $m>C(n)$ and any $d\ge1$ one has
\[
      M_{m-n}\big(n,m(A_d-1)\big)=d^n.
\]
Indeed $mL-D\le mA_d$ forces $P_n(z)\le n!A_d$ and
equality requires $H=0$. The only maximizing generic
closure is $\mathfrak m^d$ by \cite[Theorem~1.1]{LiLech}.

\section{The third term and its dependence on the budget}
\label{sec:third}

\subsection{Location between consecutive powers}

For any regular local ring of fixed dimension $n\ge2$ let
$\mathcal E_n(B)$ be the largest multiplicity of a primary
ideal of colength at most $B$, with $\mathcal E_n(0)=0$.
The initial ideal and parameter comparisons of the introduction
show that for integral $B\ge1$ one can take monomial ideals
and the answer is independent of the ring.

In fact $\mathcal E_n$ increases strictly. From a monomial
maximizer remove just the least pure power of the first variable
from its exponent ideal. The remaining upper set has colength one
larger and its Newton polyhedron is strictly smaller, since the
first intercept has increased. The lost volume is positive by
convexity and full dimension. Thus every maximizing ideal uses
its full budget, and is integrally closed since integral closure
preserves multiplicity. We also use the convention that the unit
ideal has multiplicity zero.

In both problems $Z$ denotes the corresponding maximum.
For the equation problem set $m=n+p$ and $B=1+q/m$.
In either problem define
\[
 d=\max\{j:A_j\le B\},\qquad T=B-A_d,\qquad
 \sigma=(n!T)^{1/n},\qquad
 \theta=\frac{T}{A_{d+1}-A_d}.
\]
Thus $0\le\theta<1$ and $\sigma=O_n(d^\alpha)$.
Use the constants $b=\binom n2$, $r=n-1$, $\alpha=r/n$
and $\beta=1/\max(1,r-1)$. Put
\[
       R_n(\sigma,d)=1+\sigma^{r\alpha}
                              +\sigma^r(\sigma/d)^\beta.
\]

\begin{theorem}[The varying third term]\label{thm:third}
As $d\to\infty$ one has uniformly for integral budgets
\begin{equation}\label{eq:budget}
 \boxed{\quad
 \mathcal E_n(B)=d^n+n!T-b\sigma^r+O_n(R_n(\sigma,d)).
 \quad}
\end{equation}
For all $m\ge m_0(n):=\lceil\max\{n,4C(n),4r!\}\rceil$,
with $B=1+q/m$ and $Z=M_p(n,q)$, one has
\begin{equation}\label{eq:third}
 \boxed{\quad
 Z=d^n+n!T-b\sigma^r+
                 O_n\big(R_n(\sigma,d)+\sigma^r/m\big).
 \quad}
\end{equation}
More precisely the deficit $d^n+n!T-Z$ lies between
\[
      (1-C(n)/m)b\sigma^r-O_n(R_n(\sigma,d))
       \quad\text{and}\quad b\sigma^r+O_n(R_n(\sigma,d)).
\]
In both problems every maximizer has order $d$ for all
sufficiently large $d$, uniformly in the indicated range.
For equations the order refers to the minimum order of the
generic rows. If $T\to\infty$, the left side of
\eqref{eq:profile} is $o(t)$ for all colength maximizers,
and for the maximizing generic closures when also
$m\to\infty$. Here $u=\sigma$ for colength and $u\sim\sigma$ for equations.
\end{theorem}

In particular write $X=n!q/m$ for equations or $X=n!B$
for the integral colength problem. In the former case
let $m\to\infty$ with no restriction on its rate relative
to $X\to\infty$. For either maximum $Z$ we obtain
\begin{equation}\label{eq:osc}
  \boxed{\qquad
  \frac{X-bX^\alpha-Z}{X^{\alpha^2}}
                 = b(n\theta)^\alpha+o(1).\qquad}
\end{equation}
Indeed $d^n+n!T=X-bX^\alpha+O_n(1+d^{n-2})$ and
$n!(A_{d+1}-A_d)\sim n d^{n-1}$. Here
$n-2< n\alpha^2$. All $\theta$-limits in $[0,1]$ occur
by taking integral budgets, including approach to one
from below. Hence the set of subsequential limits is
exactly $[0,bn^\alpha]$. Thus no single
constant describes the next coefficient. Even for fixed
$m\ge m_0(n)$ the normalized deficit has limit inferior
zero and strictly positive limit superior. In dimension $n\ge3$
we do not identify its full limiting profile at such fixed $m$.
Corollary~\ref{cor:direction} below does give the sharp
correction at fixed $m$ on a growing interval near each power.

\subsection{A construction with three successive orders}

For integers $0\le k\le j\le d$, use the monomials of
exponents $v$ satisfying
\[
   |v|\ge d,\qquad |v|+v'\ge d+j,\qquad
   |v|+2v'\ge d+j+k,\qquad v'=\sum_{i>1} v_i .
\]
Their ideal has colength $A_d+A_j+A_k$ and
multiplicity at least $d^n+j^n+k^n$. Indeed beyond
the first simplex take coordinates $(|v|-d,v_2,\ldots,v_n)$.
In them the next two cuts are those of
Lemma~\ref{lem:twoorders}. Their removed region has
$v'\le j\le d$, so the inverse coordinate change is
permitted. This counts the lattice points and the
normalized volumes, and the Newton polyhedron is contained
in the region satisfying the inequalities.

Take $j$ largest with $A_j\le T$ and $k$ largest with
$A_k\le T-A_j$. For large $d$ these satisfy the required
ordering. Since $j=\sigma+O_n(1)$, $k=O_n((1+\sigma)^\alpha)$
and $T-A_j-A_k=O_n((1+k)^r)$, this proves for both maxima
\begin{equation}\label{eq:thirdlower}
              Z\ge d^n+n!T-b\sigma^r-O_n(1+\sigma^{r\alpha}).
\end{equation}
For equations use the integral closure of the constructed
ideal as a point family. Taking just the first power also
gives $Z\ge d^n$.

\subsection{Selecting the correct order}

\begin{proof}[Proof of Theorem~\ref{thm:third}]
Use $L,a,z,H,E,t,u$ of Section~\ref{sec:res} at a maximizer,
so $z^n=Z$. Set $\rho=0$ for the colength problem, and
$\rho=C(n)/m$ for equations. Our choice gives $\rho\le1/4$. In the equation
problem $mL-D\le mB$ by Proposition~\ref{prop:envelope}.
Theorem~\ref{thm:dim} gives in both problems
\[
          P_n(z)+n!(1-\rho)H\le n!B .
\]
In particular $d\le z<d+1$, $a\le d$. Define the deficit
$\Delta=d^n+n!T-Z$. Then
\begin{equation}\label{eq:deficit}
 0\le n!(1-\rho)H+n!(F(z)-F(d))
    \le\Delta\le b\sigma^r+O_n(1+\sigma^{r\alpha}).
\end{equation}
Hence $E\ll_n H=O_n(1+\sigma^r)$ and $t=O_n(1+T)$ by
Theorem~\ref{thm:res}. Also
\[
                L=B-\Delta/n!+H+F(z)-F(d)
                    =B+O_n(1+\sigma^r).
\]

Suppose $a<d$ along a sequence with $d\to\infty$.
Since $A_d-A_a\le t=O_n(d^r)$, we have $a=d-O_n(1)$.
The inequality
\[
        t\ge T+(A_d-A_{d-1})-O_n(1+\sigma^r)
\]
forces $T\gg_n d^r$ and then $t/T\ge2-o(1)$ since
$T<A_{d+1}-A_d$. Now $u\to\infty$ and $u=o(a)$.
By \eqref{eq:small} and \eqref{eq:deficit},
\[
      b\sigma^r+o(\sigma^r)\ge
            (1-\rho)(b-o(1))u^r
          \ge \left(\tfrac34\,2^\alpha-o(1)\right)b\sigma^r .
\]
This is impossible since $\alpha\ge1/2$. This sequence
argument proves the uniform assertion $a=d$.

Now $t=T+O_n(1+\sigma^r)$ and $u=\sigma+O_n(1)$.
For bounded $\sigma$ the desired estimates already
follow from \eqref{eq:deficit}. Otherwise substitute
\eqref{eq:small} in that inequality, observing that
$r-1\le r\alpha$. This gives the asserted two-sided
bounds. When $\rho\to0$ and $T\to\infty$, the same squeeze
gives $n!H\sim b u^r$, proving the profile conclusion.
\end{proof}

For three variables the colength result reads
\[
 \mathcal E_3(A_d+T)=d^3+6T-3(6T)^{2/3}
                          +o(T^{2/3})
\]
uniformly as $T\to\infty$ with $0\le T<A_{d+1}-A_d$.
There is no positive lower bound required on $T/d^2$. For the equations the normalized
third term in \eqref{eq:osc} is $3(3\theta)^{2/3}$
when $m\to\infty$.

\begin{corollary}\label{thm:fixed}
Uniformly for $m\ge m_0(n)$, as $X=n!q/m\to\infty$,
\[
 M_p(n,q)=X-bX^\alpha+O_n(X^{\alpha^2}).
\]
\end{corollary}
\begin{proof}
This follows from \eqref{eq:third}, since $d\asymp_n X^{1/n}$,
$\sigma=O_n(d^\alpha)$ and
$d^n+n!T=X-bX^\alpha+O_n(1+d^{n-2})$.
\end{proof}

\section{Exact recursions and the size of the residual set}
\label{sec:recur}

\subsection{Two different recursions}

Keep $d,T$ and $A_d$ of Section~\ref{sec:third}.
For equations define for an integer $h\ge0$
\begin{equation}\label{eq:partition}
 \mathcal P_{n,p}(h)=
 \max\left\{\sum_i M_p(n,c_i)\ \middle|\
      c_i\in\mathbb Z_{\ge0},\quad
      \sum_i(c_i+p+1)\le h\right\},
\end{equation}
including the empty list. Here $n$ stays fixed and the initial order tends to
infinity. Each part pays the net cost of a common zero once its
position on the exceptional divisor is allowed to vary.

\begin{theorem}[An interval of exact reduction]\label{thm:recur}
For fixed $n\ge2$ there is $\epsilon_n>0$ such that the following
hold for all sufficiently large $d$ in $A_d\le B<A_{d+1}$.
For integral colength budgets, whenever $T^{\alpha^2}\le\epsilon_n d$,
\begin{equation}\label{eq:ec}
     \boxed{\quad \mathcal E_n(A_d+T)=d^n+\mathcal E_n(T).\quad}
\end{equation}
For $m=n+p\ge m_0(n)$, whenever
$T^{\alpha^2}+T^\alpha/m\le\epsilon_n d$ and
$h=q-m(A_d-1)=mT$,
\begin{equation}\label{eq:mp}
     \boxed{\quad M_p(n,m(A_d-1)+h)=d^n+\mathcal P_{n,p}(h).\quad}
\end{equation}
The cutoffs are independent of $m$. In particular the second
maximum stays at $d^n$ for $0\le h\le p$ and first increases to
$d^n+1$ at $h=p+1$.
\end{theorem}

For $n=3$ the colength recursion holds on the entire interval.
For equations in three variables the interval is also covered
when $m\ge C d^{1/3}$ for a sufficiently large constant $C$.
At fixed $m\ge m_0(3)$ it includes $T\le c d^{3/2}$. In higher
dimensions the colength range includes $T\le c_n d^{n^2/(n-1)^2}$
within the interval. We prove the assertions here for $n\ge3$.
The plane case follows independently in Section~\ref{sec:plane}.

\subsection{Excluding distant standard monomials}

Choose a strongly stable monomial maximizer for colength. For
equations take a maximizing ideal family in
\eqref{eq:envelope} and use the generic initial ideal of its
ordinary initial forms in graded reverse lexicographic order.
In both cases $M$ denotes the resulting monomial ideal, of order
$d$ by Theorem~\ref{thm:third}. The symbols $S,K,E_M$ refer
to Section~\ref{sec:res}. The excess $E$ and the multiplicity
$Z$ are taken before the degeneration. Write $\mu=0$ for
colength and $\mu=1/m$ for equations.

\begin{lemma}\label{lem:tail}
Assume $n\ge3$ and, for equations, $m\ge m_0(n)$.
If $T^{\alpha^2}+\mu T^\alpha\le\epsilon_n d$ with
$\epsilon_n$ sufficiently small and $d$ sufficiently large, then
each horizontal coordinate of every $(v,j)\in S$ is less than
$d/(2r)$. In particular $|v|<d/2$.
\end{lemma}
\begin{proof}
Recall $t=L-A_d$, $u=(n!t)^{1/n}=\sigma+O_n(1)$.
If $u$ is bounded, the assertion follows from lower closure
and $|S|=t$. For $u$ large we have
\begin{equation}\label{eq:tailbudget}
 n!E_M\le n!E\le b u^r+O_n(U),\qquad
 U=1+u^{r\alpha}+\mu u^r .
\end{equation}
Indeed $E=t-T+\Delta/n!$, $t-T\le\mu C(n)H$, and we use
\eqref{eq:deficit} and $r-1\le r\alpha$.
By decreasing $\epsilon_n$ and increasing the cutoff for $d$,
we may suppose $U/d\le\delta$ for any prescribed small
$\delta>0$ depending only on $n$. In particular
$u^{r-1}/d\le\delta u^{-1/n}$ because $r\alpha=r-1+1/n$.

For $i=0,1,2$ take $b_i=\lfloor(i+1)d/(8r)\rfloor$, with
$b_{-1}=0$. Let $k_i$ be the least nonnegative integer such that
every point of $S$ with all coordinates at least $k_i$ has
all horizontal coordinates strictly below $b_i$.
If $k_i>0$, a point of $S$ with every coordinate at least $k_i-1$
has some horizontal coordinate $v_h\ge b_i$. On the tail
$v_h\ge b_{i-1}$, use \eqref{eq:tail} with
$c=b_{i-1}e_h$ and a different horizontal coordinate as the
boundary coordinate. This is where $r\ge2$ is needed.
The box under the point supplies at least
$(b_i-b_{i-1}+1)k_i^{r-1}$ terms counted with their heights.
Thus the gap on that tail is at least $c_n d k_i^{r-1}$,
also trivially when $k_i=0$.

For $i=1,2$ the part retained by translating through
$k_{i-1}{\bf1}$ is disjoint from that tail, even for the
half-open boxes. This translation is admissible in
Section~\ref{sec:res}. Its retained gap, by \eqref{eq:trim},
satisfies
\[
 n!(|S'|-|K'|)\ge b u^r-O_n((1+k_{i-1})u^{r-1}).
\]
Indeed $t-|K'|\ll_n(1+k_{i-1})u^r$ and
$1-y^\alpha\le1-y$ on $[0,1]$. Adding the disjoint gaps gives
\[
 dk_0^{r-1}\ll_n u^r,\qquad
 dk_i^{r-1}\ll_n U+(1+k_{i-1})u^{r-1},\qquad i=1,2.
\]
The first bound uses only the whole gap in \eqref{eq:tailbudget}.
For $\delta\le1$ these bounds imply successively
\[
 k_0\ll_n u^{r/(n(r-1))},\qquad
 k_1\ll_n 1+u^{1/(n(r-1)^2)},\qquad k_2^{r-1}\ll_n\delta .
\]
In the last step the term from $k_1$ is bounded by a constant
times $\delta u^{-1/n+1/(n(r-1)^2)}$. The exponent is zero
for $n=3$ and negative for $n>3$. Thus the factor $\delta$
is retained even in dimension three.
Take $\delta$ small enough to force $k_2=0$. Then
each $v_h<b_2<d/(2r)$, as required.
\end{proof}

\subsection{The colength recursion}

\begin{proof}[Proof of \eqref{eq:ec} for $n\ge3$]
By Lemma~\ref{lem:tail} the translation in
\eqref{eq:trim} can be taken to be zero.
The ideal with standard set $S$ has colength $T$ and
multiplicity at least $n!|K|=\mathcal E_n(A_d+T)-d^n$.

Conversely choose a monomial maximizer $N$ at budget $T>0$.
At this smaller budget Theorem~\ref{thm:third} and
\eqref{eq:deficit} give
\[
 \ord N\ll_n T^{1/n},\qquad H_N\ll_n 1+T^{\alpha^2}.
\]
In fact the distance in budget from the last power is
$O_n(T^\alpha)$. Bounded budgets are absorbed by the constants.
As $1/n\le\alpha^2$ for $n\ge3$, \eqref{eq:res} puts all
standard exponents, and their boxes, over $|v|<d/2$ after
decreasing $\epsilon_n$. The same holds for the Newton complement.

Keep exactly those monomials $(v,k)$ of degree at least $d$
for which $(v,|v|+k-d)$ belongs to the exponent ideal of $N$.
This defines an ideal by upward closure. Beyond the removed
simplex the unimodular change $(v,k)\mapsto(v,|v|+k-d)$
counts all standard exponents of $N$ and the entire Newton
complement, since the inverse gives a nonnegative last coordinate
there. The colength is $A_d+T$ and the multiplicity is at least
$d^n+e(N)$ by containment of the new Newton polyhedron in
the imposed convex constraints. For $T=0$ take the ordinary power.
\end{proof}

\begin{corollary}\label{cor:greedy3}
In dimension three the computation of $\mathcal E_3(B)$ reduces
to successively subtracting the largest affordable $A_d$ and
adding $d^3$, followed by one optimization with bounded budget.
There are $O(1+\log\log(B+3))$ subtractions.
\end{corollary}
\begin{proof}
Here $T^{\alpha^2}=O(d^{8/9})=o(d)$.
After each subtraction the new budget is $O(B^{2/3})$, so
above a fixed cutoff its logarithm contracts by a fixed factor.
\end{proof}

\subsection{Concentration in a maximizing list}

\begin{lemma}\label{lem:list}
For $m\ge m_0(n)$ let $Y=n!h/m$, $x_i=n!(c_i+p+1)/m$ and
$e_i=M_p(n,c_i)$ for a list attaining \eqref{eq:partition},
ordered by nonincreasing $x_i$. As $Y\to\infty$,
\begin{align*}
 \sum_i e_i&=Y-bY^\alpha+O_n(Y^{\alpha^2}),\\
 Y-x_1&=O_n(Y^\alpha),&
 \sum_{i>1} x_i^\alpha&=O_n(Y^{\alpha^2}).
\end{align*}
\end{lemma}
\begin{proof}
In any maximizing list, $\sum x_i\le Y$. In fact
\[
 x_i-e_i\ge n!\big(F(z_i)+(1-C(n)/m)H_i-r/m\big)
                     \gg_n z_i^r+H_i ,
\]
where $z_i=e_i^{1/n}$ and $H_i$ refers to a maximizing closure
at cost at most $c_i$. This follows from
\eqref{eq:envelope}, Theorem~\ref{thm:dim} and
$r/m\le b/(2n!)$. Since $e_i\gg_n x_i$ for large $x_i$ by
the power construction, we have
\[
       x_i-e_i\ge c x_i^\alpha,\qquad
       x_i-e_i\ge f(x_i):=b x_i^\alpha-C x_i^{\alpha^2}
\]
for positive constants depending only on $n$. The second
estimate uses Corollary~\ref{thm:fixed}.
Its argument differs from $x_i$ by at most $n!$.
The first estimate for bounded $x_i$ uses $z_i\ge1$,
and $x_i$ is uniformly bounded away from zero.
Conversely the single part $h-(p+1)$ gives
$Y-\sum e_i\le bY^\alpha+O_n(Y^{\alpha^2})$.
The function $f(x)/x$ is eventually decreasing to zero.
Thus for $Y$ sufficiently large every part has
$(x_i-e_i)/x_i\ge f(Y)/Y$, using the first estimate
on a fixed bounded interval. The unspent budget has
deficit equal to its full size. Summing gives the reverse
inequality for the first assertion of the lemma.

Let $x_1$ be the largest part. Then $x_1/Y\to1$.
Otherwise $x_1\le(1-\delta)Y$ along a subsequence with
fixed $0<\delta<1$. The preceding argument with
$(1-\delta)Y$ as upper bound on the parts gives a
deficit at least $(b(1-\delta)^{\alpha-1}-o(1))Y^\alpha$,
a contradiction. Put $v=Y-x_1=o(Y)$. The other parts
and the unspent budget contribute at least $c'v^\alpha$
to the deficit when $v\ge1$, by subadditivity of the
power $\alpha$. The largest part contributes at least
$bY^\alpha-O_n(vY^{\alpha-1}+Y^{\alpha^2})$.
Since $vY^{\alpha-1}=o(v^\alpha)$ for $v>0$, we get
$v=O_n(Y^\alpha)$. Keeping the contributions from all smaller parts gives
\[
 c\sum_{i>1}x_i^\alpha
 \le Y-\sum e_i-(x_1-e_1)
 \ll_n Y^{\alpha^2}+vY^{\alpha-1}\ll_n Y^{\alpha^2},
\]
since $2\alpha-1\le\alpha^2$. This proves the lemma.

\end{proof}

\subsection{Interpolation on the exceptional divisor}

We give the details needed to count a collection of
arbitrary primary ideals on the blowup. Fix finitely
many distinct points $P_i$ of the exceptional
$\mathbb P^{n-1}$, all in a common affine chart with
coordinates $v$ and radial variable $x$. For primary
ideals $J_i$ at these points put $L_i=l(J_i)$.
For polynomials of order at least $d$, division by $x^d$
upstairs gives expressions
\[
                  \sum_{j\ge0} x^j f_{d+j}(v),
                    \qquad \deg f_{d+j}\le d+j
\]
with independently variable coefficients up to the
degree cutoff. If polynomials of degree at most $d$
in $v$ span the direct sum of the quotients modulo $(J_i,x)$,
the divided expressions map onto the direct sum of the full
quotients. First interpolate modulo $x$, then correct successively
modulo $x^{j+1}$ by adding $x^j$ times an angular polynomial.
Nilpotence terminates the procedure. In particular a degree cutoff
$N\ge d+\max_i L_i$ suffices once the angular condition holds.

We also need interpolation modulo $\mathfrak m_iJ_i$,
where $\mathfrak m_i$ is the maximal ideal at $P_i$.
If $\mathfrak m_i^{\lambda_i}\subseteq J_i$, it suffices that
$\sum_i(\lambda_i+1)\le d$ to interpolate these classes and
a value at any one further point on the divisor.
Indeed a quotient killed by the $\lambda_i+1$ power of the
angular maximal ideal is spanned in degrees at most $\lambda_i$.
To reach a target at one mark multiply by powers of affine
linear forms vanishing separately at all other marks and
nonzero at the target. Their product is a unit there, so its
inverse can be absorbed into the target class. Give the extra
point exponent one. The total degree needed is at most the
sum of all exponents minus one. Now lift in $x$ as before,
taking $N\ge d+\max_i(\lambda_i+1)$. For a further point outside
the chart, choose a chart containing it and all marks.
The radial equation changes by a unit on overlaps, preserving
the tests.

\subsection{Why the local costs add}

\begin{proof}[Upper bound in \eqref{eq:mp} for $n\ge3$]
Take a maximizing closure family and $m$ general rows in its
incidence. The order is $d$ by Theorem~\ref{thm:third}.
Take generic coordinates in which the reverse lexicographic
initial ideal is as in Lemma~\ref{lem:tail}. One constant
coordinate change suffices since $\mathrm{GL}_n(\mathbb C)$
is Zariski dense even over the coefficient extension.

Consider the degree-$d$ space of initial forms of the closure.
In the chart $x_n=1$ its pivots include all monomials $v^\gamma$
of degrees $\lceil d/2\rceil$ through $d$ by Lemma~\ref{lem:tail}.
Indeed a missing pivot corresponds to $(\gamma,0)\in S$.
Reverse lexicographic order in the homogeneous degree puts larger
horizontal degrees first. Thus row reduction expresses all the
indicated pivots modulo the base ideal through monomials of
degree below $\lceil d/2\rceil$. The degree-$d$ pivots exclude
base points at infinity. Reduction in degree $\lceil d/2\rceil$
and multiplication show that this finite base scheme has its
entire affine coordinate algebra spanned in lower degrees.
General $m$ rows have no
additional common direction by the incidence of a point
of dimension $n-1$ with $m$ independent value conditions.

Divide by $x^d$ on the blowup. At each base point take
$J_i$ to be the integral closure of the divided row
ideal. It is primary, since off the exceptional divisor
the zero was isolated and the base on it is finite.
It contains the divided transforms of every member of
the original closure, by pulling back and dividing
integral equations. In particular the direct sum of the quotients modulo $(J_i,x)$
is a quotient of the affine base algebra just described. The
angular interpolation condition follows. One has
\begin{equation}\label{eq:split}
                   Z=d^n+\sum_i e(J_i).
\end{equation}
Indeed take $n$ general combinations, which are reductions
at the origin and at all marks, with no additional base
points on the divisor. Outside the finite base locus the first
$n-1$ leading forms impose $n-1$ independent conditions at a
fixed point. The incidence there has dimension at most that of
the coefficient space, so the general intersection is finite.
Hence these forms cut a complete intersection of length $d^{n-1}$
on the divisor. Their initial forms are a regular sequence, so the
curve cut by the first $n-1$ combinations has multiplicity
$d^{n-1}$ at zero. The divided equations cut its strict
transform near the exceptional divisor, since the intersection
is a complete intersection curve meeting the divisor in a finite
scheme and has no associated point supported there. Generic
branch lengths are preserved because the blowup is an
isomorphism away from the exceptional divisor. On each
normalized reduced branch the last row contributes $d$ times
the branch order plus the order of the last divided row.
Summing with the generic branch lengths gives $d^n$ plus the
local lengths of the divided systems, as claimed.

Use algebraic coordinates centered separately at each
mark and let $D_i$ be the dimension of the family of
its local ideals, taking the closure of the geometric
generic datum over the constants. Put
$c_i=m(L_i-1)-D_i\ge0$. By Proposition~\ref{prop:envelope},
$e(J_i)\le M_p(n,c_i)$. At fixed marks and ideals,
membership of all divided rows costs $m\sum L_i$ in the
order-at-least-$d$ space by interpolation. Varying a
mark contributes at most $r$ parameters and its ideal
at most $D_i$, even when the data are dependent. Since
the order already costs $m(A_d-1)$, this proves
\[
                 \sum_i(c_i+p+1)
                  =\sum_i(mL_i-D_i-r)\le h .
\]
All counts are in sufficiently long jets. There is no circular
choice of cutoff. The incidence is available in arbitrarily
large stable degrees. By reductions, $L_i\le e(J_i)$, and
\eqref{eq:split} bounds their sum by $Z$ independently of $N$.
One may take $N\ge\max(q+1,d+Z)$ from the outset. This proves the upper
bound.
\end{proof}

\subsection{Realizing a maximizing list}

\begin{proof}[Lower bound in \eqref{eq:mp} for $n\ge3$]
Choose a maximizing list in \eqref{eq:partition}.
For each part choose a closure family of dimension $D_i$
realizing $e_i=M_p(n,c_i)$ at cost at most $c_i$.
Its effective budget is $1+c_i/m=x_i/n!+r/m$.
By Theorem~\ref{thm:third} and \eqref{eq:deficit}, its
generic ideal has order $O_n(1+x_i^{1/n})$ and
$H_i\ll_n 1+x_i^{\alpha^2}$, since the distance from the
preceding power is $O_n(1+x_i^\alpha)$. For bounded $x_i$
the same bounds follow from $L_i\le1+c_i/(p+1)$.
Thus \eqref{eq:res} gives
$\mathfrak m_i^{\lambda_i}\subseteq J_i$ with
$\lambda_i\ll_n 1+x_i^{\alpha^2}$ since $1/n\le\alpha^2$.
As each $x_i$ is bounded below by a positive constant, the
smaller parts satisfy $\lambda_i+1\ll_n x_i^\alpha$.
Lemma~\ref{lem:list} gives
\begin{equation}\label{eq:pack}
             \sum_i(1+\lambda_i)\ll_n 1+T^{\alpha^2}.
\end{equation}
For bounded $T$ this follows directly from $\sum x_i\le n!T$.
The empty list is allowed. Taking $\epsilon_n$ sufficiently small
makes the left side at most $d$.

Vary the ordered
distinct points freely and the ideals independently in
their local coordinates. Impose membership of the divided
rows at every mark. Interpolation modulo $\mathfrak m_iJ_i$
shows that general rows in this incidence give general
classes in $J_i/\mathfrak m_iJ_i$, hence reductions
simultaneously. One extra value can be prescribed, so a
general tuple has no additional base point on the divisor
by the same incidence count. A positive-dimensional
zero germ would have a strict transform meeting the exceptional
divisor by properness, contradicting the fact that the divided ideals are primary at the marks
and have no other base points.
The tuple recovers the marks up to permutation and recovers
the ideals by integral closure there. Projection is
generically finite. Thus its cost is
\[
          m(A_d-1)+\sum_i(mL_i-D_i-r)\le q.
\]
The affine jet constructions are algebraic on open
coordinate charts, and all finite interpolation degrees
can be accommodated in stable degrees. Equation~\eqref{eq:split}
gives the required multiplicity. For the first jump use
$M_p(n,0)=1$, since generic linear parts have full rank.
\end{proof}

For example in three variables take $d$ sufficiently
large and $m$ in the range of this theorem. With
$q_0=m(\binom{d+2}{3}-1)$, the values from $q_0$ through
$q_0+m-3$ are exactly $d^3$, and the value at $q_0+m-2$
is $d^3+1$. The shift by $m-2$ comes from the two
coordinates of a direction in the exceptional plane.

\subsection{One direction carries the leading contribution}

\begin{corollary}\label{cor:direction}
In the interval of Theorem~\ref{thm:recur}, if $T\to\infty$
and $m\ge m_0(n)$, then
even at fixed $m$,
\begin{equation}\label{eq:fixedthird}
       M_p(n,q)=d^n+n!T-b(n!T)^\alpha+O_n(T^{\alpha^2}).
\end{equation}
At a maximizing generic closure one point of the exceptional
divisor contributes $n!T-O_n(T^\alpha)$ to \eqref{eq:split}.
All other points together contribute $O_n(T^\alpha)$.
\end{corollary}
\begin{proof}
The value follows by Lemma~\ref{lem:list} and \eqref{eq:mp}.
For $n\ge3$ the same lemma gives the concentration at the
largest part, since $e_1\le x_1$ and $\sum_{i>1}x_i=O_n(Y^\alpha)$
with $Y=n!T$.
For a maximizing closure the list in the upper bound
of \eqref{eq:mp} must attain the partition maximum
with equality in every local contribution. Hence the
assertion holds for its actual points. In the plane the same
argument applies to the list of subtrees below the root in
Section~\ref{sec:plane}, with the cost of each subtree given
by the sum of its weights' costs.
\end{proof}

\begin{example}[A small-order obstruction]\label{ex:small}
The recursion cannot be applied indiscriminately at small
orders. In three variables $A_3=10$ and $\mathcal E_3(3)=4$.
For the latter, a monomial standard set of size three has
shape $1,x,x^2$ or $1,x,y$ up to permutation, giving
multiplicities three and four. But the ideal of monomials
$x^i y^j z^k$ with $2i+j+k\ge4$ has colength $10+3=13$
and multiplicity $2\cdot4\cdot4=32$. Thus
$\mathcal E_3(13)\ge32>3^3+\mathcal E_3(3)$.
The ideal in the example has order two. This illustrates
why the order selection in Theorem~\ref{thm:third}
precedes the reduction on the exceptional divisor.

Even the correct order alone does not suffice. Let
$I=\mathfrak m^4+x\mathfrak m^2$ in $\mathbb C[[x,y,z]]$.
It has order three and colength $A_3+4=14$, since the four
degree-three monomials in $y,z$ survive. The Newton polyhedron
satisfies $i+j+k\ge3$ and $2i+j+k\ge4$. Beyond the simplex
of degree three, put $s=i+j+k-3$. The second inequality removes
at least the additional normalized volume
\[
              6\int_0^1\int_0^{1-s}(3+s-i)\,di\,ds=9 .
\]
Thus $e(I)\ge36>27+\mathcal E_3(4)=35$, where
$\mathcal E_3(4)=8$ by the sharp bound and $\mathfrak m^2$.
Here the degree-three forms have a common line on the exceptional
plane. This is precisely the kind of base locus the tail estimate
excludes at large orders.
\end{example}

\section{The full plane interval}\label{sec:plane}
For $n=2$ a finite calculation lets us include every $m\ge3$.
Set $w_p(j)=(p+2)\binom{j+1}{2}-1$ for positive $j$.

\begin{theorem}[The plane formula]\label{thm:plane}
For every $p,q\ge0$,
\begin{equation}\label{eq:plane}
 \boxed{\ M_p(2,q)=
   \max\left\{\sum_{i=1}^t m_i^2\ \middle|\
     m_i\ge1,\quad\sum_{i=1}^t w_p(m_i)\le q+p+1\right\}.\ }
\end{equation}
The $m_i$ are integers and $t\ge1$.
\end{theorem}
\begin{proof}

We recall the plane calculation, including the
colength formula of Hoskin and Deligne
\cite{Hos,Del,JV}, to keep track of
which configurations attain the dimension bound.
For the parameter spaces of infinitely near points and their
maps to Hilbert schemes see Kleiman and Piene
\cite[Theorems~3.10 and~5.7]{KP}. We give the free-chain
construction directly for use with the row costs.
Within this proof $m$ denotes a local weight and $p+2$ is the row count.
For a primary ideal take its order $m$ at the
origin, blow up and divide by the exceptional
factor of order $m$. On the exceptional projective
line the new base points form a finite set, by a
nonzero initial form of degree $m$. The transformed
ideals $I_j$ there are primary. If their orders
are $m_j$, then $\sum m_j\le m$ by the same
initial form. At each step
\begin{equation}\label{eq:planeidentities}
 \begin{aligned}
 e(I)&=m^2+\sum_j e(I_j),\\
 \ell(R/\overline I)&=\binom{m+1}{2}
                  +\sum_j\ell(R_j/\overline{I_j}).
 \end{aligned}
\end{equation}
For the first equality take two general combinations
giving reductions at the origin and at every
transformed base point. Away from the marks, a common zero
would impose two independent conditions at a point varying in
a line, so general combinations have none there. On branches of the first
curve the second function contributes $m$ times
branch order plus its divided order upstairs.
The weighted sum of branch orders is $m$, giving
the equality as in \eqref{eq:split}.
For the second, a series of order at least $m$
is integral over $I$ exactly when its divided
function is integral at all the marks, by the
arc criterion. Evaluation onto the product of
the local quotients is surjective. Indeed in a
chart containing the marks, with radial variable
$s$ and angular coordinate $z$, the divided series
has coefficient of $s^k$ an arbitrary polynomial
in $z$ of degree at most $m+k$. Modulo $s$ the
sum of the lengths of the local quotients is
at most $m$, by the initial form. Interpolation
on the affine line therefore gives surjectivity
modulo $s$ and successively in every power of $s$.
This proves the second equality. Integral closure
before transformation has the same effect after
taking closures at the marks, by dividing integral
equations. The first equality terminates the process.

The resulting weighted cluster, including its
positions, determines the ideal closure by
successive membership. With $t$ vertices there
are at most $t-1$ position parameters. These
dimension counts are algebraic. In affine charts
one translates the angular coordinate at each
chosen point and tests divisibility by the prescribed
power of the radial variable. The final linear
conditions on series are finite since the tree
is finite and the colength is fixed. At bounded
multiplicity there are finitely many weighted
shapes. Thus a family with these weights costs
at least
\[
 (p+2)\left(\sum_i\binom{m_i+1}{2}-1\right)-(t-1)
           =\sum_i w_p(m_i)-(p+1)
\]
by the incidence of Proposition~\ref{prop:envelope}.

We show that every rooted tree obeying
$\sum_{j\text{ child of }i}m_j\le m_i$ attains the dimension bound.
Choose each child freely on the new exceptional
line, distinct from the others and away from earlier
exceptional curves. Induct from the leaves, using
the ideal $\mathfrak m^m$ at a leaf. At a parent
of weight $m$ let the ideal consist of all series
of order at least $m$ whose divided functions
belong to the given child ideals $J_j$. This is
an integrally closed ideal by the order valuation
and the child membership tests. In the child
chart the image of $J_j$ modulo the radial
coordinate has colength exactly $m_j$ because the
direction of the previous exceptional curve is
not a child of that vertex. This assertion is
part of the induction, and is immediate at a leaf.

Thus the available initial forms at the parent
are all degree $m$ forms vanishing to order
$m_j$ at the children. Indeed every such form
lifts by the successive interpolation just used.
They have no other common zero and have exact
common orders $m_j$. The divided rows generate
each $J_j$ locally. To see this prescribe at one
child an arbitrary class in $J_j/\mathfrak m_jJ_j$
and zero modulo the ideals at all the others.
Use the same interpolation with $\mathfrak m_jJ_j$
at that one child. The sum of lengths modulo
the radial variable has increased by one, to
at most $m+1$, still within the available
$m+k+1$ coefficients. Nakayama gives generation.
This verifies the induction and recovers the
chosen tree from the ideal. All membership
constructions here give primary ideals since
sufficiently high powers satisfy the finite tests.

The freely chosen positions form an irreducible
parameter space of dimension $t-1$ up to finite
reordering. The ideal recovers the positions
and weights, so the image has this dimension.
Every multiset occurs, since a chain ordered by
nonincreasing weights satisfies $\sum_{j\text{ child of }i}m_j\le m_i$.
General rows in a constructed ideal give reductions.
This proves \eqref{eq:plane}.
\end{proof}

\begin{corollary}\label{c:optimal}
The optimal constant in \eqref{eq:dim} for $n=2$ is
$2+\sqrt2$. At positive excess equality is attained by the
family of all colength-two ideals.
\end{corollary}
\begin{proof}
Let $a$ denote the root weight, $S$ the sum of the remaining
weights and $V$ the sum of their squares. Then $D\le S$ and
$2H=S-(\sqrt{a^2+V}-a)$ by \eqref{eq:planeidentities}.
If $S>0$, then $V\le\min(aS,S^2)$. Writing $t=a/S$ gives
\[
 \frac{\sqrt{a^2+V}-a}{S}
 \le\sqrt{t^2+\min(t,1)}-t\le\sqrt2-1.
\]
The last function increases up to one and decreases thereafter.
Thus $D\le 2H/(2-\sqrt2)$. The case $S=0$ is a power.
Two unit weights give $D=1$, $L=e=2$ in the free family
$(f,\mathfrak m^2)$ with the linear form $f$ varying up
to scalar, proving sharpness.
\end{proof}

\subsection{When the largest affordable weight is forced}

Write $m=p+2$, $W_m(j)=mA_j-1$ for $j\ge1$, and let $K_m(b)$
be the maximum of $\sum j^2$ for a multiset of weights with
total cost at most $b$, allowing the empty multiset. Denote the
same maximum for costs $A_j$ by $R(b)$. By the point formulas
and the free-chain realization,
\[
 \mathcal E_2(b)=R(b),\qquad M_p(2,q)=K_m(q+m-1).
\]
For the first equality we may work over $\mathbb C$ by monomial
comparison. Integral closure can only reduce the colength, and
every multiset occurs on a free chain. Also $K_m(h)=\mathcal P_{2,p}(h)$ by concatenation.
Indeed the cost of the weights for a local problem with budget
$c$ is at most $c+p+1$. Conversely a nonempty list of cost $b$
fits in a single local problem with $c=b-(p+1)\ge0$.
For $m=2$, $W_2(j)=j^2+j-1\ge j^2$, so unit weights give
$M_0(2,q)=q+1$.

A related triangular-number optimization occurs in
Hashuga, Herbine and Jensen \cite[Definition~5.2 and Theorem~5.5]{HHJ}.
Since unit items fill any unused integral capacity,
\[
 2b-R(b)=\min_{\sum A_{j_i}=b}\sum_i j_i .
\]
Their function $\mu(b)$ instead minimizes $\sum_i(j_i+1)$ over
the same partitions. The difference depends on the number of
parts. For example, at $b=12$ the partitions $6+6$ and $10+1+1$
both have index sum six, whereas the respective sums of the
shifted indices are eight and nine. The row problem also changes
the capacity by discounting each item.

\begin{theorem}[Sharp plane cutoffs]\label{thm:cutoffs}
For all $m\ge3$ and $0\le h<m(d+1)$,
\begin{equation}\label{eq:cut}
 K_m(W_m(d)+h)=d^2+K_m(h)\qquad(d\ge53).
\end{equation}
For $0\le T<d+1$ integral,
$R(A_d+T)=d^2+R(T)$ for $d\ge48$.
In both statements every optimal multiset contains $d$ for
$d\ge151$. Each cutoff is sharp, uniformly over the indicated
budgets and, for \eqref{eq:cut}, the indicated row counts.
\end{theorem}

The proof gives a purely analytic cutoff of $5000$. The smaller
cutoffs use a finite computer-assisted verification. We specify
the full calculation below. The accompanying Python program
also checks the residual comparisons by an independent recurrence.

\begin{proof}
Scale costs by $2/m$ for $K_m$ and by $2$ for $R$. An item
$j$ costs $j^2+j-c$ with $c=2/m$ or $0$, respectively.
The capacity is $d^2+d-c+2T$, where $T=h/m$ or the integral
remainder for $R$. Set
\[
 l=\lfloor T\rfloor,\quad g=2l+2-R(l),\quad G=g+3/4 .
\]
If an optimum of value $Z$ omits $d$, its largest item
$a=d-k$ satisfies $k\ge1$. Compare with $d$ and a list for
$R(l)$. Then $Z\ge d^2+R(l)$ and the total penalty
$\sum(j-c)$ is at most $d-c+g$. For $d\ge53$ and $d>3g$
one must have $a>d/2$. Indeed for $j\le d/2$,
$(j-c)/j^2\ge4/(3d)$, treating $j=1$ separately.
Otherwise the penalty is at least $4d/3$.

Write $v_1,\ldots,v_t$ for the other weights and
$V=\sum v_i^2$. Since $\sum v_i-\sqrt V$ is nondecreasing
in each variable, their penalty is at least
$\sqrt V+t/3-\sqrt t\ge\sqrt V-3/4$. Consequently
\begin{equation}\label{eq:necessary}
     2dk-k^2+R(l)\le V\le(k+G)^2,\qquad
     t/3-\sqrt t\le k+g-\sqrt V.
\end{equation}
The right endpoint minus the left endpoint of the first
inequality is convex in $k$.

\emph{Large orders.}
In scaled capacity $y\ge0$ with $c=0$, choose the largest
$j$ with $j^2+j\le y$, allowing $j=0$.
The remainder is less than $2j+2$. Filling it with unit weights
gives value at least $y-2\sqrt y-2$. Applying this last estimate
to the remainder after the first choice at $y=2l$ yields
\[
 g\le \sqrt{2l}+2\sqrt{2\sqrt{2l}+2}+4 .
\]
For $d\ge5000$, put $s=\sqrt{2d+2}\ge100$. Then
$1+G\le\sqrt{2l}+3s/8$, since $2\sqrt{2s+2}+23/4\le3s/8$.
In particular $d>4G$ and $d>3g$. At $k=d/2$ the upper bound
on $V$ is below $3d^2/4$. At $k=1$,
\[
 (1+G)^2\le2l+57s^2/64<2l+s^2-1-g=2d-1+R(l).
\]
Convexity excludes every $1\le k\le d/2$.

\emph{Finite reduction.}
Compute $R(0)=0$ and
$R(b)=\max_{A_j\le b,\ j\ge1}(j^2+R(b-A_j))$ in increasing
order to $b=4999$. For each $0\le l\le4999$ put
$D=\max(53,l)$. The integer checks in the first two lines
of Table~\ref{tab:checks} give $D>3g$ and exclude $k=3,D/2$
in \eqref{eq:necessary} at $d=D$. They continue to do so at
$k=3,d/2$ for $d\ge D$ by monotonicity, since $D>G$.
By convexity only $k=1,2$ remain. Enumerate the triples
$(l,d,k)$ with these two $k$ and
\[
 D\le d\le\min\!\left(4999,
       \left\lfloor\frac{(k+G)^2+k^2-R(l)}{2k}\right\rfloor\right).
\]
For each triple $(k+g-3)^2<2dk-k^2+R(l)$, so
\eqref{eq:necessary} gives $t/3-\sqrt t<3$, hence $t\le23$.

For $0\le b\le899$ put $C_0(b)=0$ and successively compute
\[
 C_t(b)=\max_{\substack{j\ge1\\ A_j\le b}}
            (j^2+C_{t-1}(b-A_j)),\qquad 1\le t\le23,
\]
with an empty maximum equal to $-\infty$. These are the best
values using exactly $t$ items at triangular cost at most $b$.
Write $h=ml+u$, $0\le u<m$, and define
\[
 F_m(b,u)=\max_{0\le t\le23} C_t(b+\lfloor(u+t)/m\rfloor).
\]
This accounts for the discount of one per item. For $m>24$
the same floors occur at $m'=24$,
$u'=\max(0,24-(m-u))$. The case of no discount uses
$m'=24,u'=0$. For each triple put $v=A_d-A_{d-k}$ and compute
\[
  \delta=F_m(l+v,u)-F_m(l,u)-2dk+k^2
       \qquad(3\le m\le24,\ 0\le u<m).
\]
The first term bounds the value left after $d-k$, since
$W_m(d)-W_m(d-k)=mv$. The second term is feasible after $d$.
Thus $\delta\le0$ permits replacement by a list containing $d$,
and $\delta<0$ rules out omission.

\begin{table}[ht]
\centering\small
\caption{Integer checks for the plane cutoffs. The endpoint
gap is $2Dk-k^2+R(l)-(k+G)^2$.}\label{tab:checks}
\begin{tabular}{@{}lr@{}}
\toprule
Test & Result\\
\midrule
Minimum of $D-3g$ & $5$\\
Nonpositive endpoint gaps at $3$ or $D/2$ & $0$\\
Candidate triples for $k=1,2$ & $4767,\ 67$\\
Maximum $d$ and maximum $l+v$ among candidates & $459,\ 891$\\
Failures of $(k+g-3)^2<2dk-k^2+R(l)$ & $0$\\
Comparisons and maximum $\delta$ & $1\,435\,698,\ 0$\\
Ties and largest $d$ at a tie & $3548,\ 150$\\
\bottomrule
\end{tabular}
\end{table}

The largest index required for $C_t$ is at most
$891+\lfloor(2+23)/3\rfloor=899$.
This proves both assertions for $d\ge53$. For $48\le d\le52$
direct use of $R$ above gives $R(A_d+T)-d^2-R(T)=0$ for all
$255$ pairs $0\le T\le d$. The following witnesses show sharpness.
The last column uses $R(T)$ or the same one-dimensional recurrence
with costs $W_m(j)$ at budget $h$, allowing the empty list
of value zero.
\[
\begin{array}{ccrcrr}
 \text{cost}&d&T\text{ or }h &\text{without }d&
                  \text{value}&\text{best with }d\\ \hline
 A_j&47&44&(46,13)&2285&2284\\
 W_5&52&264&(51,14)&2797&2796\\
 A_j&150&150&(149,24)&22777&22777\\
 W_5&150&749&(149,24)&22777&22777
\end{array}
\]
In the last two rows equality is sufficient by the already
proved recursions.
\end{proof}

These formulas finish the plane case of
Theorem~\ref{thm:recur}. For $m\ge3$ a repeated greedy
removal reduces the largest affordable weight to
$O(\sqrt{d+1})$ at each step. Hence $O(1+\log\log(d+3))$
removals suffice before a bounded optimization. Uniformly
in $m\ge3$ one obtains
\[
             M_p(2,q)=d^2+2T-\sqrt{2T}+O(1+T^{1/4}).
\]
Indeed a maximizing list containing $d$ has remaining value
$V\ge R(l)=2T-O(1+\sqrt T)$, and the remaining penalty is
at least $\sqrt V-3/4$. The opposite estimate is the greedy
bound for $g$ in the proof.

\section*{AI use declaration}
OpenAI's ChatGPT assisted with the mathematical arguments, literature
searches, finite computations and preparation of the text.

\end{document}